\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{enumitem}
\usepackage{booktabs}
\definecolor{ink}{HTML}{184D63}
\definecolor{dualc}{HTML}{B4472E}
\definecolor{cellc}{HTML}{CFE0E8}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={Arm exponents with repeated colours in critical planar random-cluster models},pdfauthor={Yan Ru Pei},pdfkeywords={random-cluster model, FK percolation, arm exponents, conformal loop ensemble, multiple SLE, isoradial graphs}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\D}{\mathbb D}

\newcommand{\1}{\mathbf 1}
\newcommand{\cl}[1]{\overline{#1}}
\newcommand{\LP}{\mathrm{LP}}
\newcommand{\CLE}{\mathrm{CLE}}
\newcommand{\SLE}{\mathrm{SLE}}
\newcommand{\CR}{\operatorname{CR}}

\newcommand{\cZ}{\mathcal Z}
\newcommand{\cR}{\mathcal R}

\newcommand{\cF}{\mathcal F}

\newcommand{\nn}[1]{\lVert #1\rVert}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\setlist{itemsep=1.5pt,topsep=3pt,parsep=1pt}
\tikzset{every picture/.append style={line width=0.6pt}}
\title{\bfseries Arm exponents with repeated colours in critical\\ planar random-cluster models}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 24, 2026\\[3pt]\small\url{https://doi.org/10.5281/zenodo.25612621}}
\begin{document}
\maketitle
\begin{abstract}
We consider the critical random-cluster model on the square lattice with cluster weight \(1\le q<4\), and disjoint arms between the boundaries of two concentric boxes of radii \(r<R\), which are open or dual-open in a prescribed cyclic order. We assume that both colours occur and that no three consecutive arms have the same colour. If \(2j\) pairs of neighbouring arms have different colours and \(f\) pairs have the same colour, we show that the probability of the event is \((r/R)^{\beta+o(1)}\) with \(\beta=((4j+f(\kappa-4))^2-(\kappa-4)^2)/(8\kappa)\) and \(\kappa=4\pi/\arccos(-\sqrt q/2)\). For example, the exponent is \(1-2/\kappa\) for two open arms and one dual-open arm, and \(3\kappa/8-1\) for two neighbouring open arms and two neighbouring dual-open arms. For the nested conformal loop ensemble \(\CLE_\kappa\) in the plane, \(4<\kappa\le6\), we prove the corresponding estimates up to constants. The values follow from rules of Duplantier, and Wu stated some of them for crossings of one \(\SLE_\kappa\). The case \(f=0\) and the case of five arms are known. The proof follows multiple \(\SLE_\kappa\) with additional marked points of weight zero between the curves. It uses the convergence of the loops of the model to \(\CLE_\kappa\), a theorem from a preprint in the OpenAI Math Release. It is not yet refereed, and a public audit disputes its proof. The other unrefereed inputs are listed in Section~1.3. We also note that the one-arm exponent and the exponents for \(f=0\) are the same on all doubly periodic isoradial graphs, for example on the triangular and the hexagonal lattice. This combines a comparison theorem of Duminil-Copin, Li and Manolescu with the values on the square lattice.
\end{abstract}

\section{Introduction}

\subsection{Results}

Let \(1\le q<4\), and let \(\phi\) be the random-cluster measure with cluster weight \(q\) on the square lattice \(\Z^2\) at the critical point \(p_c=\sqrt q/(1+\sqrt q)\) \cite{BDC}. It is unique \cite{DST}. The dual edge \(e^*\) of an edge \(e\) is called open if \(e\) is closed. Let \(\Lambda_n=[-n,n]^2\), and
\begin{equation}\label{eq:kappa}
\kappa=\frac{4\pi}{\arccos(-\sqrt q/2)}\in(4,6].
\end{equation}
An arm between \(\partial\Lambda_r\) and \(\partial\Lambda_R\) is a path of open edges, or a path of open dual edges, which joins these two boundaries in the region between them. We call these the two colours. For \(2j\) disjoint arms which alternate between the two colours in cyclic order, the exponents were determined in \cite{PeiA}. They are
\begin{equation}\label{eq:A}
A_{2j}=\frac{16j^2-(\kappa-4)^2}{8\kappa}.
\end{equation}
Here we consider other orders of the colours. Let \(w\) be a cyclic word of letters \(1\) (open) and \(0\) (dual-open), and suppose that both letters occur and that no three consecutive letters are equal. Then \(w\) has an even number \(2j\ge2\) of pairs of neighbours which are different, and a number \(f\) of pairs of neighbours which are equal. So it has \(2j+f\) letters, and \(0\le f\le2j\). For example \(j=f=1\) for \(110\), and \(j=1\), \(f=2\) for \(1100\). Let \(\mathcal A_w(r,R)\) be the event that there are \(2j+f\) disjoint arms between \(\partial\Lambda_r\) and \(\partial\Lambda_R\) with the colours \(w\) in counterclockwise order. For radii which are not integers we take integer parts. Let \(\pi_w(r,R)=\phi(\mathcal A_w(r,R))\), and let \(r_w\) be the smallest \(r\) for which \(\mathcal A_w(r,R)\) is not empty for every \(R\ge r\). Set
\begin{equation}\label{eq:beta}
\beta_w=\beta_{j,f}=\frac{(4j+f(\kappa-4))^2-(\kappa-4)^2}{8\kappa}.
\end{equation}

\begin{theorem}\label{th:main}
Let \(1\le q<4\), and let \(w\) be as above. Then
\[
\pi_w(r,R)=\Bigl(\frac rR\Bigr)^{\beta_w+o(1)},
\]
where \(o(1)\) tends to zero as \(R/r\to\infty\), uniformly in \(r\ge r_w\). Moreover there are \(0<c<C<\infty\), which depend on \(q\) and \(w\), such that for \(0<\rho\le\frac14\)
\begin{equation}\label{eq:fixed}
c\,\rho^{\beta_w}\le\liminf_{R\to\infty}\pi_w(\rho R,R)\le\limsup_{R\to\infty}\pi_w(\rho R,R)\le C\rho^{\beta_w}.
\end{equation}
The upper bounds remain true if neighbouring arms of the same colour are only required to have no common edge.
\end{theorem}

The last sentence refers to the event \(\widehat{\mathcal A}_w(r,R)\supset\mathcal A_w(r,R)\) that there are \(2j+f\) arms, grouped into \(2j\) blocks of equal colours as in \(w\), such that arms from different blocks are disjoint, two arms from the same block have no edge in common, and any choice of one arm from each block gives \(2j\) arms which alternate in the cyclic order of the blocks.

Table~\ref{tab:values} shows some values. For \(q=1\) the exponent is \(((2j+f)^2-1)/12\) and depends only on the number of arms. For \(q>1\) it depends on \(j\) and \(f\). For the word \(1100\) it is \(3\kappa/8-1\). This is the predicted dimension of the energy density of the critical Potts model. For \(1<q<4\) it is also the mixing-rate exponent of the random-cluster model, again if the loops converge to \(\CLE_\kappa\) \cite{LWZ,PeiM}.

\begin{table}[ht]
\centering
\begin{tabular}{llcccc}
\toprule
\(w\) & \((j,f)\) & \(\beta_w\) & \(q=1\) & \(q=2\) & \(q=3\)\\
\midrule
\(110\) & \((1,1)\) & \(1-2/\kappa\) & \(2/3\) & \(5/8\) & \(7/12\)\\
\(1100\) & \((1,2)\) & \(3\kappa/8-1\) & \(5/4\) & \(1\) & \(4/5\)\\
\(11010\) & \((2,1)\) & \(2\) & \(2\) & \(2\) & \(2\)\\
\(110110\), \(110100\) & \((2,2)\) & \((\kappa+4)(3\kappa-4)/(8\kappa)\) & \(35/12\) & \(21/8\) & \(143/60\)\\
\(1101010\) & \((3,1)\) & \(3+6/\kappa\) & \(4\) & \(33/8\) & \(17/4\)\\
\bottomrule
\end{tabular}
\caption{Some exponents of Theorem~\ref{th:main}. They do not change if the two colours are exchanged.}
\label{tab:values}
\end{table}

The second result is about the scaling limit. Let \(Q_s=\{x\in\R^2:\nn x<s\}\), where \(\nn x\) is the maximum norm. An \((s,t)\)-\emph{strand} of a collection of loops is an arc of a loop with one end on \(\partial Q_t\), the other end on \(\partial Q_s\), and all other points in \(Q_t\setminus\cl{Q_s}\). Let \(X(s,t)\) be the number of \((s,t)\)-strands. A path in \(\cl{Q_t}\setminus Q_s\) which joins \(\partial Q_s\) and \(\partial Q_t\) is called \emph{free} if it does not meet any \((s,t)\)-strand. The strands can touch but do not cross each other, and they divide the region between the two boundaries into \(X(s,t)\) gaps. (The precise meaning for strands that touch is given in Section~\ref{sec:notation}.) Let \(F(s,t)\) be the number of gaps which contain a free path, and
\begin{equation}\label{eq:chi}
\chi(s,t)=2X(s,t)+(\kappa-4)F(s,t).
\end{equation}
We call this number the \emph{charge} of the region between the two boxes.

\begin{theorem}\label{th:cle}
Let \(4<\kappa\le6\), \(j\ge1\) and \(0\le f\le2j\), and let \(\Gamma\) be the nested \(\CLE_\kappa\) in the whole plane. There are \(0<c<C<\infty\) such that
\[
c\,s^{\beta_{j,f}}\le\Prob\bigl(\chi(s,1)\ge4j+f(\kappa-4)\bigr)\le C\,s^{\beta_{j,f}}\qquad\text{for }0<s\le\tfrac12 .
\]
\end{theorem}

The third result is about other graphs. An \emph{isoradial} graph is a planar graph embedded in the plane such that every face is inscribed in a circle of radius one whose centre is in the interior of the face. We consider \emph{doubly periodic} graphs, that is, graphs which are invariant under two independent translations. Let \(\theta_e\in(0,\pi)\) be the angle under which an edge \(e\) is seen from the centre of the circle of a neighbouring face, and put
\begin{equation}\label{eq:weights}
y_e=\sqrt q\,\frac{\sin(\varrho(\pi-\theta_e))}{\sin(\varrho\theta_e)},\qquad \varrho=\frac1\pi\arccos\frac{\sqrt q}2,\qquad p_e=\frac{y_e}{1+y_e}.
\end{equation}
Let \(\phi_G\) be the random-cluster measure on \(G\) with cluster weight \(q\) and edge parameters \(p_e\). It is unique \cite[Theorem~1.1]{DLM}. For \(0<r<R\) let \(\mathcal A_1(r,R)\) be the event that an open path joins \(\partial\Lambda_r\) and \(\partial\Lambda_R\) in \(\Lambda_R\setminus\Lambda_r\), and \(\mathcal A_{2j}(r,R)\) the event that \(2j\) disjoint paths, alternately open and dual-open in cyclic order, do so.

\begin{theorem}\label{th:iso}
Let \(G\) be a doubly periodic isoradial graph with the weights \eqref{eq:weights}, and let \(1\le q<4\) and \(j\ge1\). There is \(r_0\) such that, as \(R/r\to\infty\), uniformly in \(r\ge r_0\),
\[
\phi_G(\mathcal A_1(r,R))=\Bigl(\frac rR\Bigr)^{\xi_1+o(1)},\quad \xi_1=\frac{(8-\kappa)(3\kappa-8)}{32\kappa},\qquad
\phi_G(\mathcal A_{2j}(r,R))=\Bigl(\frac rR\Bigr)^{A_{2j}+o(1)}.
\]
\end{theorem}

\begin{corollary}\label{co:lattices}
In particular, Theorem~\ref{th:iso} holds for the following lattices with constant weights in each direction, where \(p=y/(1+y)\) for each edge.
\begin{enumerate}[label=(\roman*)]
\item The square lattice with \(y_1y_2=q\).
\item The triangular lattice with \(y_1y_2y_3+y_1y_2+y_2y_3+y_3y_1=q\). The homogeneous case is \(y^3+3y^2=q\).
\item The hexagonal lattice with \(y_1y_2y_3-q(y_1+y_2+y_3)=q^2\). The homogeneous case is \(y^3-3qy=q^2\).
\end{enumerate}
The lattices are embedded isoradially, or as an invertible linear image of this embedding.
\end{corollary}

\begin{corollary}\label{co:two}
For the graphs of Theorem~\ref{th:iso} and vertices \(x\ne y\) of \(G\), \(\phi_G(x\leftrightarrow y)=|x-y|^{-2\xi_1+o(1)}\) as \(|x-y|\to\infty\), uniformly in \(x\) and \(y\). So the spin correlation of the critical Potts model with \(2\) and \(3\) states on \(G\) decays with the exponents \(1/4\) and \(4/15\).
\end{corollary}

For \(q=1\), \(2\) and \(3\) the values of \(\xi_1\) are \(5/48\), \(1/8\) and \(2/15\). Theorem~\ref{th:iso} does not cover words with equal neighbours. The reason is explained in Section~\ref{sec:isoproof}.

\subsection{Earlier work}\label{sec:earlier}

\paragraph{The values.} The exponents \(\beta_{j,f}\) follow from the rules of Duplantier \cite[Section~10]{Du} for the composition of random paths, although he does not write them out in this form. One uses (10.32) there, with the weight \(2/\kappa\) for each strand and the weight \((\kappa-4)/\kappa\) from (10.28) for each passage. Wu \cite[Theorem~3, (9) and (10)]{WuP} states them for crossings of one \(\SLE_\kappa\), \(4<\kappa<8\), in the case \(f=1\) and for one kind of words with \(f=2\), and gives them for the critical model with \(q=2\) in Theorem~4 there. For \(w=100100\) and \(q=2\) the value \(21/8\) is mentioned on p.~6 there as a belief, with reference to a private communication with V.~Tassion. It agrees with \(\beta_{2,2}\). The proof of the upper bounds is that of Proposition~3 there, and Gao, Nolin and Qian \cite[Remark~6.3]{GNQ} found a gap in it. Nolin, Qian, Sun and Zhuang \cite[p.~7]{NQSZ} remark that \(1-2/\kappa\) should be the exponent for three arms.

\paragraph{Known cases.} For five arms and all \(1\le q<4\) the exponent \(2\) is a theorem of Duminil-Copin, Manolescu and Tassion \cite[Proposition~6.6]{DMT}, up to constants and without a scaling limit. For site percolation on the triangular lattice Smirnov and Werner \cite{SmW} found the exponents of all words which contain both colours. We are not aware of a proof on \(\Z^2\) for any other word with \(f\ge1\) and any \(1<q<4\), nor for \(q=1\) and an odd number of arms other than five. For \(q=1\) the preprint \cite[Proposition~1.1]{RS} of Reeves and Sosoe states that the probabilities of all words of the same length \(k\ge3\) which contain both colours are comparable. We did not check its proof. Together with it, Theorem~\ref{th:main} gives the exponent \((k^2-1)/12\) for all these words on \(\Z^2\), as on the triangular lattice. For even \(k\) this already follows from the alternating case. In the fuzzy Potts model the arms run through clusters which are coloured at random, and a repeated colour does not change the exponent, if the random-cluster model converges to \(\CLE_\kappa\) \cite{KSL}. That is a different event.

\paragraph{Isoradial graphs.} Theorem~1.4 of Duminil-Copin, Li and Manolescu \cite{DLM} states that the probabilities of \(\mathcal A_1\) and \(\mathcal A_{2j}\) on \(G\) and on \(\Z^2\) are comparable. The values on \(\Z^2\) are known for \(\mathcal A_1\) from \cite[Lemma~5.4]{OAI3} and \cite[Theorem~1.4]{PeiN}, and for \(\mathcal A_{2j}\) from \cite{PeiA}. So Theorem~\ref{th:iso} is a direct consequence of known results. We state it because we did not find it in the literature.

\subsection{What the results rest on}\label{sec:status}

Theorems~\ref{th:main} and~\ref{th:cle} use the results of \cite{PeiA} and parts of their proofs, and so everything that these rest on. This is discussed in detail in \cite[Section~1.3]{PeiA}. We repeat the main points. None of the preprints named here has been refereed as far as we know.
\begin{itemize}
\item The convergence of the loops of the critical model in the plane to the nested whole-plane \(\CLE_\kappa\) is Theorem~1.1(ii) of the preprint \cite{OAI} from the OpenAI Math Release. A public audit \cite{Jardine}, carried out with AI agents, concludes that this theorem is not established by the proof as written, because of an estimate in Section~9.3 there. AI readers examined the objection for us. The first two agreed with the audit, the later ones did not, and neither do we. The reasons are given in \cite{PeiA,Saving}. The point is not settled, and Theorems~\ref{th:main} and~\ref{th:cle} depend on it. So do the exponents \(A_{2j}\) in Theorem~\ref{th:iso}.
\item Three theorems on multiple \(\SLE_\kappa\) and \(\CLE_\kappa\) are from the preprint \cite{AMY} of Ambrosio, Miller and Yuan.
\item A bound for four crossings of an annulus by loops is from our preprint \cite[Proposition~C.11]{PeiB}. It is used only in the proof of Lemma~\ref{le:arms}(ii), and through this lemma in the upper bounds of Theorems~\ref{th:main} and~\ref{th:cle}.
\item Quasi-multiplicativity for words with two equal neighbours is \cite[Proposition~6.3]{DMT}. The proof there refers to the proof for \(q=2\) in \cite{CDH}. It is used only for the lower bound in Theorem~\ref{th:main} when \(r/R\) tends to zero, not for \eqref{eq:fixed}.
\end{itemize}
The exponent \(\xi_1\) on \(\Z^2\) does not depend on the disputed theorem. The proof in \cite{PeiN} uses other unrefereed preprints, which are listed there. One of them, on the Gaussian limit of the six-vertex height function, is also from the OpenAI Math Release. All checks of this paper, and of our papers cited here, were made with AI tools. They do not replace peer review.

\subsection{Idea of the proof}

Two neighbouring arms of different colours are separated by an arc of a loop, and two neighbouring arms of the same colour need not be. So \(2j\) alternating arms correspond to \(2j\) crossings of the annulus by loops. If one more arm is to run next to an arm of its own colour, then the two crossings on both sides of them must leave a passage. In the scaling limit the crossings on both sides can touch each other, since \(\kappa>4\), and then there is no passage. So we need the probability that there are \(2j\) crossings and that \(f\) of the gaps between neighbouring crossings are free. If there are more crossings, fewer free gaps are needed. The charge \(\chi\) in \eqref{eq:chi} takes this into account.

In \cite{PeiA} the crossings are followed from outside with a martingale \(\CR^{-A_{2j}}G_\alpha\) for a multiple \(\SLE_\kappa\), where \(\CR\) is the conformal radius of the unexplored domain. Here we add a marked boundary point \(y\) in each of the \(f\) gaps and ask that these points stay on the boundary of the unexplored domain until the end (Figure~\ref{fig:one}, left). If the curves get the charge \(2\), then each \(y\) gets the charge \(\kappa-4\). The conformal weight of this charge is zero, so the position of \(y\) does not matter for the scaling, and the exponent changes from \(A_{2j}\) to \(\beta_{j,f}\). This gives an exact identity (Proposition~\ref{pr:exact}). It shows that given points survive down to scale \(s\), with tips that are not close to each other, with probability at most \(Cs^{\beta_{j,f}}\), where \(C\) does not depend on the points or on the starting points of the curves.

The main difficulty is that the surviving points are not given. One would like to replace each of them by one of finitely many points. If two curves touch the boundary on both sides of a short piece \(J\) which contains the surviving point, then none of the chosen points needs to survive. We show that this is unlikely if the curves do not return from small scales, because it gives six crossings of a small annulus, or four crossings near the boundary of a box (Lemma~\ref{le:bad}, Figure~\ref{fig:one}, right). A curve that returns from a small scale gives two additional crossings, and all \(f\) passages are still there. So the charge is larger by at least \(4\) in the annulus of the return (Lemma~\ref{le:return}), and such an event has a larger exponent. This gives a recursion over the scales, inside an induction from large to small charges.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.95]
\begin{scope}
\draw[black!55] plot[smooth cycle,tension=0.7] coordinates {(2.7,0.2)(2.2,1.6)(0.9,2.45)(-0.7,2.2)(-2.2,1.9)(-2.75,0.3)(-2.2,-1.5)(-0.8,-2.4)(1.0,-2.2)(2.3,-1.4)};
\fill[cellc] (-0.6,-0.6) rectangle (0.6,0.6);
\draw (-0.6,-0.6) rectangle (0.6,0.6);
\draw[ink,line width=1.1pt] plot[smooth,tension=0.8] coordinates {(2.2,1.6)(1.5,1.75)(1.5,1.0)(1.9,0.4)(1.2,0.55)(0.6,0.3)};
\draw[ink,line width=1.1pt] plot[smooth,tension=0.8] coordinates {(-2.2,1.9)(-1.6,1.3)(-1.9,0.6)(-1.2,0.9)(-1.0,0.1)(-0.6,0.2)};
\draw[dualc,dashed,line width=0.9pt] plot[smooth,tension=0.7] coordinates {(0.1,2.42)(0.3,1.9)(-0.2,1.5)(0.2,1.1)(0,0.6)};
\foreach \p in {(2.2,1.6),(-2.2,1.9)} \fill \p circle (1.6pt);
\foreach \p in {(0.6,0.3),(-0.6,0.2)} \fill[ink] \p circle (1.8pt);
\fill[dualc] (0.1,2.42) circle (1.9pt);
\node at (0,0) {\small\(Q_s\)};
\node at (0.1,2.72) {\small\(y\)};
\node at (2.5,1.8) {\small\(x_1\)};\node at (-2.5,2.1) {\small\(x_2\)};
\node at (1.7,-1.1) {\small\(W\)};
\end{scope}
\begin{scope}[xshift=7.2cm]
\draw[black!55] plot[smooth,tension=0.7] coordinates {(-3,1.5)(-2,1.75)(-1.0,1.55)(-0.62,1.62)};
\draw[black,line width=1.3pt] plot[smooth,tension=0.8] coordinates {(-0.62,1.62)(-0.5,2.1)(-0.15,2.3)(0.25,2.25)(0.5,2.0)(0.55,1.6)};
\draw[black!55] plot[smooth,tension=0.7] coordinates {(0.55,1.6)(1.0,1.5)(2,1.8)(3,1.5)};
\draw[dualc,densely dotted,line width=1.1pt] plot[smooth,tension=0.9] coordinates {(-0.62,1.62)(-0.05,1.42)(0.55,1.6)};
\draw[ink,line width=1.1pt] plot[smooth,tension=0.8] coordinates {(-2.6,1.6)(-1.9,0.7)(-1.0,1.0)(-0.4,1.35)(-0.38,2.17)};
\draw[ink,line width=1.1pt] plot[smooth,tension=0.8] coordinates {(-0.38,2.17)(-0.22,1.3)(-0.7,0.5)(-0.5,-0.5)};
\draw[ink,line width=1.1pt] plot[smooth,tension=0.8] coordinates {(2.6,1.65)(1.8,0.8)(0.9,1.05)(0.3,1.35)(0.42,2.1)};
\draw[ink,line width=1.1pt] plot[smooth,tension=0.8] coordinates {(0.42,2.1)(0.14,1.3)(0.7,0.5)(0.5,-0.5)};
\fill[dualc] (0.02,2.33) circle (1.9pt);
\node at (0.02,2.62) {\small\(J\ni y\)};
\node at (0.98,1.78) {\small\(c_J\)};
\node at (-2.75,1.2) {\small\(h\)};\node at (2.75,1.2) {\small\(h'\)};
\fill[cellc] (-1.1,-1.4) rectangle (1.1,-0.5);
\draw (-1.1,-1.4)--(-1.1,-0.5)--(1.1,-0.5)--(1.1,-1.4);
\end{scope}
\end{tikzpicture}
\caption{Left: two strands from the marks \(x_1\), \(x_2\) of \(W\), for \(j=f=1\). The marked point \(y\) survives if the strands leave a passage from \(Q_s\) to \(y\) (dashed). Right: a short piece \(J\) of the boundary behind a crosscut \(c_J\) (dotted). The shaded region is a part of a smaller box around \(0\). If two strands \(h\) and \(h'\) touch \(J\) on both sides of \(y\), there are four crossings by \(h\) and \(h'\) near \(c_J\), and two more by the arc on which \(J\) lies.}
\label{fig:one}
\end{figure}

\section{Loops and arms}

\subsection{Notation and inputs}\label{sec:notation}

We use the notation of \cite{PeiA} and refer to it for the inputs listed there as (I1) to (I9). The model on the lattice \(\delta\Z^2\) has the law \(\phi_\delta\), and \(\Gamma_\delta\) is the collection of its loops. They separate open and dual-open clusters. A \emph{tile} is a square whose diagonals are an edge and its dual edge. Exactly one of the two diagonals is open, and loops do not cross an open diagonal. We write \(X_\delta(s,t)\) for the number of \((s,t)\)-strands of \(\Gamma_\delta\). The end of a strand on \(\partial Q_s\) is its \emph{tip}. Let \(Q_s(v)=v+Q_s\). A \emph{crossing} of \(Q_b(v)\setminus\cl{Q_a(v)}\) is a strand for the boxes around \(v\), and \(X_v(a,b)\) is the number of crossings by loops of \(\Gamma\).

By (I1), \(\Gamma_\delta\) converges in law to the nested whole-plane \(\CLE_\kappa\) \(\Gamma\), and along a sequence \(\delta\to0\) we can assume that the convergence is almost sure. Let \(\mathcal E\) be the countable random set of all values of the maximum norm at its local extrema along loops of \(\Gamma\). The proof of \cite[Lemma~4]{PeiA} shows that if \(s,t\notin\mathcal E\), then for small \(\delta\) the \((s,t)\)-strands of \(\Gamma_\delta\) and \(\Gamma\) are matched, and matched strands converge uniformly with their tips. Since the law of \(\Gamma\) is invariant under scaling, \(\Prob(s\in\mathcal E)\) does not depend on \(s\), and since \(\mathcal E\) is countable, it is zero.

Arcs of loops of \(\Gamma\) can touch each other, but they do not cross. When we speak of the cyclic order of strands, or of the sector between two of them, we mean the disjoint strands of \(\Gamma_\delta\) which converge to them, for small \(\delta\). This does not depend on \(\delta\): almost surely different \((s,t)\)-strands have different tips, by \cite[Lemma~11]{PeiA}, whose proof works in the same way for every \(t>s\) in place of \(\frac32s\), with a bound that depends on \(t/s\). (For \(t\ge\frac32s\) an \((s,t)\)-strand contains an \((s,\frac32s)\)-strand with the same tip. For \(t<\frac32s\) the strands start outside the boxes of radius \(t-s\) around the points of \(\partial Q_s\), and this radius takes the place of \(\frac s2\) there.) So the cyclic order is that of the tips on \(\partial Q_s\). A path which has a positive distance from two strands lies in the same sector between them for all small \(\delta\). So in topological arguments we can treat strands as disjoint curves. In particular the \((s,t)\)-strands divide the region between \(\partial Q_s\) and \(\partial Q_t\) into \(X(s,t)\) sectors, if \(X(s,t)>0\), which we call the \emph{gaps} of this region, and \(F(s,t)\) is the number of gaps which contain a free path. We put \(F(s,t)=0\) if \(X(s,t)=0\). The number \(X(s,t)\) is even, because loops are closed.

By \cite[Theorem~2]{PeiA} and scaling, for every \(i\ge1\) there is \(C\) such that for all \(0<a<b\)
\begin{equation}\label{eq:even}
\Prob(X_0(a,b)\ge2i)\le C\Bigl(\frac ab\Bigr)^{A_{2i}} .
\end{equation}
For \(4<\kappa\le6\) we have \(A_4\ge\frac54>1\) and \(A_6\ge\frac{35}{12}>2\).

We need two more inputs for the lattice model with mesh \(1\).

\begin{enumerate}[label=(I\arabic*),start=10]
\item\label{I:quasi} \cite[Proposition~6.3]{DMT} There is \(c>0\), which depends on \(q\) and \(w\), such that \(\pi_w(r,R)\ge c\,\pi_w(r,n)\,\pi_w(n,R)\) for \(r_w\le r\le n\le R\).
\item\label{I:four} \cite[Proposition~C.11]{PeiB} Let \(g\) be an open edge. In the tile of \(g\) there are two arcs of loops, one on each side of \(g\). We say that an arc of a loop \emph{runs along} \(g\) if it contains the point where one of these two arcs crosses \(g^*\). For \(z\in\Z^2\) and integers \(1\le m<n\) consider the event that there are four different crossings \(c_1,c_2,c_3,c_4\) of \(Q_{n^\circ}(z)\setminus\cl{Q_{m^\circ}(z)}\) by loops, in counterclockwise order, such that open clusters are on the counterclockwise side of \(c_1\) and \(c_3\) and on the clockwise side of \(c_2\) and \(c_4\), no open edge has both \(c_1\) and \(c_2\) running along it, and none has both \(c_3\) and \(c_4\) running along it. Its probability is at most \(C(m/n)^{2+c}\), where \(C,c>0\) depend only on \(q\). Here \(n^\circ\) is a number in \((n+\frac14,n+\frac12)\). By self-duality the same holds with open dual edges and dual-open clusters.
\end{enumerate}

\subsection{Charges}

For a word \(w\) as in Section~1 with \(2j\) changes of colour and \(f\) pairs of equal neighbours put
\[
\chi_w=4j+f(\kappa-4),\qquad\text{so}\quad\beta_w=\frac{\chi_w^2-(\kappa-4)^2}{8\kappa}.
\]
The word \(w\) consists of \(2j\) \emph{blocks} of equal letters, which we number in cyclic order. Let \(I_w\subset\{1,\dots,2j\}\) be the set of the \(f\) blocks with two letters. Indices of blocks and strands are taken modulo their number.

Let \(\mathcal V_w(s,t)\) be the event that there are \(2j\) different \((s,t)\)-strands \(\ell_1,\dots,\ell_{2j}\), in counterclockwise order, such that for every \(i\) the number of other \((s,t)\)-strands in the sector between \(\ell_i\) and \(\ell_{i+1}\) is even, and for every \(i\in I_w\) this sector contains a path which joins \(\partial Q_s\) and \(\partial Q_t\) and does not meet \(\ell_i\) and \(\ell_{i+1}\).

The following argument is used several times. Let \(O\) be a set of \((s,t)\)-strands, and let \(\gamma_1,\dots,\gamma_f\) be paths between \(\partial Q_s\) and \(\partial Q_t\) which do not meet the strands in \(O\) and lie in \(f\) different sectors of the complement of \(O\). Then
\begin{equation}\label{eq:count}
\chi(s,t)\ge2|O|+f(\kappa-4).
\end{equation}
Indeed, let \(n_g\) be the number of \((s,t)\)-strands which are not in \(O\) and lie in the sector with \(\gamma_g\). If \(n_g=0\), then this sector is a gap and \(\gamma_g\) is free: it has a positive distance from the strands in \(O\), and a short path from \(\gamma_g\) to a strand in another sector would have to cross one of them. So \(\chi(s,t)\ge2|O|+\sum_g(2n_g+(\kappa-4)\1_{\{n_g=0\}})\), and \(2n_g\ge2\ge\kappa-4\) if \(n_g\ge1\).

\begin{lemma}\label{le:charge}
\begin{enumerate}[label=(\roman*)]
\item If \(s'\le s<t\le t'\), then \(\chi(s,t)\ge\chi(s',t')\).
\item \(\mathcal V_w(s,t)\subset\{\chi(s,t)\ge\chi_w\}\).
\item For every \(c>0\) there is a finite set \(\mathcal W_c\) of words with \(\chi_w\ge c\) for \(w\in\mathcal W_c\), such that \(\{\chi(s,t)\ge c\}\subset\bigcup_{w\in\mathcal W_c}\mathcal V_w(s,t)\).
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let \(X(s',t')>0\), and choose a free path for \((s',t')\) in each of the \(F(s',t')\) gaps which contain one. These paths and the \((s',t')\)-strands are disjoint curves. From each of them, followed from \(\partial Q_{s'}\) to \(\partial Q_{t'}\), take the part from the last point on \(\partial Q_s\) before the first visit to \(\partial Q_t\) to this visit. We call it the \emph{main crossing} of the curve. The main crossings are disjoint and have the same cyclic order as the curves. Let \(O\) be the set of all \((s,t)\)-strands which are contained in \((s',t')\)-strands. The main crossings of the free paths do not meet \(O\), and any two of them are separated on both sides by a main crossing in \(O\). As \(|O|\ge X(s',t')\), the claim follows from \eqref{eq:count}.

(ii) Apply \eqref{eq:count} to \(O=\{\ell_1,\dots,\ell_{2j}\}\) and the paths in the sectors with \(i\in I_w\).

(iii) Let \(\mathcal W_c\) consist of the alternating word with \(2i_0\) letters, \(i_0=\lceil c/4\rceil\), and of all words with \(\chi_w\ge c\) and less than \(c/2\) blocks. Let \(\chi(s,t)\ge c\). If \(X(s,t)\ge c/2\), then \(X(s,t)\ge2i_0\), since it is even. Take \(2i_0\) consecutive strands. The number of the others is even, and they are all in one sector. So \(\mathcal V_w(s,t)\) occurs for the alternating word. If \(X(s,t)<c/2\), take all strands, and let \(w\) be a word whose blocks with two letters correspond to the gaps with a free path. Then \(\chi_w=\chi(s,t)\ge c\).
\end{proof}

\subsection{From arms to strands}

For the lattice \(\delta\Z^2\) let \(\mathcal A_w^\delta(s,t)\) and \(\widehat{\mathcal A}{}_w^\delta(s,t)\) be the events \(\mathcal A_w\) and \(\widehat{\mathcal A}_w\) for arms between \(\partial Q_s\) and \(\partial Q_t\). Two sides of a crossing always have different colours, and we speak of the colour of a side. Let \(\bar w\) be \(w\) with the two colours exchanged.

\begin{lemma}\label{le:arms}
Let \(0<s<s_1<t_1<t\).
\begin{enumerate}[label=(\roman*)]
\item If \(\Gamma_\delta\to\Gamma\) almost surely along a sequence, then almost surely on \(\mathcal V_w(s,t)\) one of the events \(\mathcal A_w^\delta(s_1,t_1)\) and \(\mathcal A_{\bar w}^\delta(s_1,t_1)\) occurs for all small \(\delta\). Hence \(\liminf_{\delta\to0}\phi_\delta(\mathcal A_w^\delta(s_1,t_1))\ge\frac12\Prob(\mathcal V_w(s,t))\).
\item \(\limsup_{\delta\to0}\phi_\delta(\widehat{\mathcal A}{}_w^\delta(s,t))\le\Prob(\chi(s_1,t_1)\ge\chi_w)\).
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Proof of (i).} Let \(\mathcal V_w(s,t)\) occur, with the strands \(\ell_i\) and the paths \(\gamma_i\), \(i\in I_w\). There is \(c>0\) such that \(\gamma_i\) has a distance larger than \(c\) from \(\ell_i\) and \(\ell_{i+1}\). For small \(\delta\) the \((s,t)\)-strands of \(\Gamma_\delta\) are matched with those of \(\Gamma\), and we denote matched strands by the same letter. In the proof of \cite[Lemma~3]{PeiA} the arcs of loops are considered which cross a slightly smaller region \(\mathbb A\), whose two boundary curves consist of tile sides. It is shown there that the sides of consecutive arcs which face each other have the same colour, that this colour alternates, and that along each side of such an arc runs a path of the colour of this side which crosses \(\mathbb A\) and is within distance \(\delta\) of the arc. The proof of \cite[Lemma~4]{PeiA} works in the same way for radii \(s_\delta\to s\) and \(t_\delta\to t\), and gives \(X_\delta(s_\delta,t_\delta)=X(s,t)\) for small \(\delta\). So for small \(\delta\) every \((s,t)\)-strand contains exactly one of these arcs, and there are no others. Let \(\ell_i'\) be the arc in \(\ell_i\). By assumption there is an even number of arcs between \(\ell_i'\) and \(\ell_{i+1}'\).

So the sides of \(\ell_i'\) and \(\ell_{i+1}'\) which face each other have the same colour \(x_i\), and \(x_i\) alternates with \(i\). Take the path of colour \(x_i\) along the side of \(\ell_i'\), and for \(i\in I_w\) also the one along the side of \(\ell_{i+1}'\). For small \(\delta\) these two are separated by \(\gamma_i\), so they are disjoint. Paths in different sectors are disjoint. The colours of these \(2j+f\) paths are \(w\) or \(\bar w\) in cyclic order. This is the first claim.

The critical measure is self-dual, and the dual lattice is a translate of \(\delta\Z^2\) by \((\frac\delta2,\frac\delta2)\). So for \(s<s_2<s_1\) and \(t_1<t_2<t\) and small \(\delta\) we have \(\phi_\delta(\mathcal A_{\bar w}^\delta(s_2,t_2))\le\phi_\delta(\mathcal A_w^\delta(s_1,t_1))\), and the second claim follows from the first one for \(s_2\) and \(t_2\).

\emph{Proof of (ii), first step: two strands come close to each other.} Let \(\Gamma_\delta\to\Gamma\) almost surely along a sequence. Suppose that \(\widehat{\mathcal A}{}_w^\delta(s,t)\) occurs for infinitely many \(\delta\) of the sequence, and that \(\chi(s_1,t_1)<\chi_w\). Let \(b\ge\chi_w\) be an integer, and let \(s<r_1<\dots<r_b=s_1\) and \(t_1=u_b<\dots<u_1<t\) be numbers which are not random. The numbers \(X_\delta(r_i,u_i)\) are even and nondecreasing in \(i\), and for small \(\delta\) they are at most \(X_\delta(s_1,t_1)=X(s_1,t_1)<\chi_w/2\). By \cite[Lemma~3]{PeiA} they are at least \(2j\ge2\), because \(2j\) of the arms alternate. So there is \(i<b\) with \(X_\delta(r_i,u_i)=X_\delta(r_{i+1},u_{i+1})\). We pass to a subsequence on which \(i\) is constant, and write
\[
s'=r_i,\quad s''=r_{i+1},\quad t''=u_{i+1},\quad t'=u_i,\qquad X=X_\delta(s',t')=X_\delta(s'',t'').
\]
By Lemma~\ref{le:charge}(i) \(\chi(s'',t'')<\chi_w\). Let \(L_1,\dots,L_X\) be the \((s',t')\)-strands of \(\Gamma_\delta\) in counterclockwise order. Each of them contains exactly one \((s'',t'')\)-strand \(\ell_k\subset L_k\), and there are no others. Let \(\mathbb S_k\) be the sector between \(L_k\) and \(L_{k+1}\) in \(Q_{t'}\setminus\cl{Q_{s'}}\).

Consider the main crossings of \(Q_{t'}\setminus\cl{Q_{s'}}\) by the arms, defined as in the proof of Lemma~\ref{le:charge}(i). An arm does not cross loops, so its main crossing is in one of the sectors \(\mathbb S_k\). We use the proof of \cite[Lemma~3]{PeiA} for two curves of tile sides close to \(\partial Q_{s'}\) and \(\partial Q_{t'}\). The number of arcs of loops which cross the region between them is at least \(X_\delta(s',t')\) and at most \(X_\delta(s'',t'')\), so it is \(X\), and each \(L_k\) contains one of them. By that proof the two sides of \(L_k\) and \(L_{k+1}\) which face each other have the same colour, which we call the colour of \(\mathbb S_k\), and it alternates with \(k\). Moreover there is another such arc between an arm and \(L_k\) if the colour of the arm differs from that of the side of \(L_k\) which faces it. So the arms in \(\mathbb S_k\) have the colour of \(\mathbb S_k\). By the same proof, two arms of different colours have an arc between them on both sides. If we choose one arm from each block of \(w\), these \(2j\) arms are disjoint and alternate. So arms from different blocks are in different sectors.

Let \(g\) be the number of blocks with two arms in the same sector, and let \(f_x\) be the number of blocks of colour \(x\) with two arms in different sectors, so \(f=g+f_0+f_1\). There are at least \(j+f_x\) sectors of colour \(x\), and there are \(X/2\) of them. Hence \(X\ge2j+2\max(f_0,f_1)\ge2j+f-g\). For small \(\delta\) we have \(X(s'',t'')=X\). If all \(g\) sectors of the first kind contained free paths for \((s'',t'')\) in the limit, in the sense that there is a free path between the strands of \(\Gamma\) which are matched with \(\ell_k\) and \(\ell_{k+1}\), then
\[
\chi(s'',t'')\ge2(2j+f-g)+g(\kappa-4)\ge4j+f(\kappa-4)=\chi_w,
\]
since \(\kappa-4\le2\). This is a contradiction. So after passing to a subsequence there are a fixed \(k\) and two arms \(a\) and \(a'\) from the same block, with main crossings in \(\mathbb S=\mathbb S_k\), such that there is no free path for \((s'',t'')\) between the strands of \(\Gamma\) which are matched with \(\ell_k\) and \(\ell_{k+1}\). Let \(x\) be the colour of \(a\) and \(a'\).

Let \(\mathbb G\) be the closed sector between \(\ell_k\) and \(\ell_{k+1}\) in \(\cl{Q_{t''}}\setminus Q_{s''}\) which contains crossings of this region by \(a\) and \(a'\). We claim that for every \(\varepsilon>0\) and all small \(\delta\) among those considered there is a path of length less than \(\varepsilon\) in \(\mathbb G\) from \(\ell_k\) to \(\ell_{k+1}\). Suppose not. Then for some \(\varepsilon>0\) and infinitely many \(\delta\) the distance of \(\ell_k\) and \(\ell_{k+1}\) within \(\mathbb G\) is at least \(\varepsilon\). The points of \(\mathbb G\) at distance \(\varepsilon/2\) from \(\ell_k\) within \(\mathbb G\) contain a connected compact set \(K_\delta\) which joins \(\partial Q_{s''}\) and \(\partial Q_{t''}\). Its points have distance at least \(\varepsilon/2\) within \(\mathbb G\) from both strands. All other \((s'',t'')\)-strands are outside \(\mathbb G\), so a path in \(\cl{Q_{t''}}\setminus Q_{s''}\) from \(K_\delta\) to one of them first meets \(\ell_k\) or \(\ell_{k+1}\). Two points of this region with Euclidean distance \(d\) are joined in it by a path of length at most \(4d\). So \(K_\delta\) has Euclidean distance at least \(\varepsilon/8\) from all \((s'',t'')\)-strands of \(\Gamma_\delta\). Let \(K\) be a limit of the sets \(K_\delta\) in the Hausdorff distance along a subsequence. It is connected, joins \(\partial Q_{s''}\) and \(\partial Q_{t''}\), and has distance at least \(\varepsilon/8\) from the \((s'',t'')\)-strands of \(\Gamma\). The points which can be joined to \(K\) by a path of length less than \(\varepsilon/16\) in \(\cl{Q_{t''}}\setminus Q_{s''}\) form a connected and relatively open set. It contains a path between the two boundaries, and this path is free and lies between the limits of \(\ell_k\) and \(\ell_{k+1}\). This is a contradiction.

\emph{Second step: four crossings of a small annulus.} Let \(\eta>0\) be a small number which depends only on the numbers \(r_i\) and \(u_i\), such that \(Q_{2\eta}(p)\subset Q_{t'-\eta}\setminus\cl{Q_{s'+\eta}}\) for all \(p\in\cl{Q_{t''}}\setminus Q_{s''}\). Let \(\varepsilon\) be much smaller than \(\eta\), and \(\delta\) much smaller than \(\varepsilon\). Take the path of the claim. It goes from \(\ell_k\) to \(\ell_{k+1}\) in \(\mathbb G\), but it may meet other parts of \(L_k\) and \(L_{k+1}\). Lift it to the universal cover of \(Q_{t'}\setminus\cl{Q_{s'}}\), which is a strip. As each \(L_n\) contains only one \((s'',t'')\)-strand, the part of \(L_n\) from the tip of \(\ell_n\) to \(\partial Q_{t'}\) does not return to \(\partial Q_{s''}\). So the lifts of the \(L_n\) are in the same order as those of the \(\ell_n\), and the lifts of \(L_k\) and \(L_{k+1}\) next to the lift of \(\mathbb G\) are neighbouring disjoint crosscuts of the strip. Let \(\sigma\) be the part of the path from its last point on the first of them, before it reaches the second one, to its first point on the second one. The interior of \(\sigma\) meets neither of the two, and only the region between them has points of both on its boundary. So \(\sigma\) is a path of length less than \(\varepsilon\) from a point \(p\in L_k\) to a point \(p'\in L_{k+1}\) in the sector \(\mathbb S\) between \(L_k\) and \(L_{k+1}\) that contains parts of \(a\) and \(a'\), and \(p\in\cl{Q_{t''}}\setminus Q_{s''}\). It divides \(\mathbb S\) into an inner and an outer part. The point \(p\) divides \(L_k\) into \(L_k^-\) and \(L_k^+\), and \(p'\) divides \(L_{k+1}\) into \(L_{k+1}^-\) and \(L_{k+1}^+\), where \(+\) stands for the part which ends on \(\partial Q_{t'}\). These four curves start in \(Q_{2\varepsilon}(p)\) and end outside \(Q_\eta(p)\). They are disjoint except for their starting points, which are the two ends of \(\sigma\), and \(\sigma\) is contained in \(Q_{2\varepsilon}(p)\). The outer part of \(\mathbb S\) is bounded by \(L_k^+\), \(\sigma\) and \(L_{k+1}^+\), and the inner part by \(L_k^-\), \(\sigma\) and \(L_{k+1}^-\). So the cyclic order of the four curves, up to their first exit from \(Q_\eta(p)\), is
\[
L_k^+,\quad L_{k+1}^+,\quad L_{k+1}^-,\quad L_k^-
\]
in one of the two orientations. In each of them take the part from the last point in \(\cl{Q_{2\varepsilon}(p)}\) before this exit to the exit. These are four crossings of \(Q_\eta(p)\setminus\cl{Q_{2\varepsilon}(p)}\) in this order.

The sides of \(L_k\) and \(L_{k+1}\) that face \(\mathbb S\) have the colour \(x\) of \(\mathbb S\). So the \(x\)-coloured sides of the first two crossings face each other, and so do those of the last two. In counterclockwise order the crossings are therefore \(c_1,\dots,c_4\) as in \ref{I:four}, where \(c_1\) is the one in \(L_k^+\) or the one in \(L_{k+1}^+\), depending on the orientation. Suppose that an edge \(g\) of colour \(x\) has a crossing contained in \(L_k\) and one contained in \(L_{k+1}\) running along it. Let \(\zeta\) be the segment of \(g^*\) between the two arcs of loops in the tile of \(g\). It joins \(L_k\) to \(L_{k+1}\), meets no loop in its interior, and lies on the \(x\)-coloured side of both. So \(\zeta\) is a crosscut of \(\mathbb S\) which separates the inner from the outer boundary of \(\mathbb S\). The arms \(a\) and \(a'\) contain paths in \(\mathbb S\) between these boundaries, which have to cross \(\zeta\). But a path of colour \(x\) can cross \(\zeta\subset g^*\) only through \(g\). So \(g\) belongs to \(a\) and to \(a'\), which is impossible. Hence there is no such edge \(g\).

So the event in \ref{I:four}, or its dual version, occurs around a lattice point \(z\) within distance \(\delta\) of \(p\), for radii \(m\le3\varepsilon/\delta\) and \(n\ge\eta/(2\delta)\). Place a grid of mesh \(\varepsilon\) in \(\cl{Q_t}\) and change the radii by another factor of at most \(2\). A sum over the at most \(C(t/\varepsilon)^2\) points of the grid shows that the probability that this happens for some \(p\) is at most \(C(t/\varepsilon)^2(\varepsilon/\eta)^{2+c}\le C_\eta\,\varepsilon^c\).

\emph{Conclusion.} For every \(\varepsilon>0\), by the first step, the probability that \(\widehat{\mathcal A}{}_w^\delta(s,t)\) occurs, \(\chi(s_1,t_1)<\chi_w\), and there is no \(p\) as in the second step tends to zero as \(\delta\to0\). So \(\limsup_\delta\phi_\delta(\widehat{\mathcal A}{}_w^\delta(s,t))\le\Prob(\chi(s_1,t_1)\ge\chi_w)+C_\eta\,\varepsilon^c\) for every \(\varepsilon\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main} from Theorem~\ref{th:cle}]
We use the lower bound in the stronger form of Proposition~\ref{pr:lower}, that is \(\Prob(\mathcal V_w(s,1))\ge cs^{\beta_w}\). Let \(0<\rho\le\frac14\) and \(\delta=1/R\). Integer parts change the radii by at most \(\delta\). So Lemma~\ref{le:arms} gives
\[
\tfrac12\Prob\bigl(\mathcal V_w(\tfrac12\rho,2)\bigr)\le\liminf_{R\to\infty}\pi_w(\rho R,R)\le\limsup_{R\to\infty}\phi\bigl(\widehat{\mathcal A}_w(\rho R,R)\bigr)\le\Prob\bigl(\chi(\tfrac32\rho,1-\tfrac12\rho)\ge\chi_w\bigr).
\]
By scaling both sides are of the order \(\rho^{\beta_w}\). This is \eqref{eq:fixed}, also for the larger event. The first statement follows from \eqref{eq:fixed} in the same way as in \cite[Section~7]{PeiA}, with \(\beta_w\) in place of \(A_{2j}\) and \(r_w\) in place of \(r_j\). For the upper bound the arms are restricted to disjoint annuli of a fixed large ratio, and the mixing bound (I3) is used. This argument applies to \(\widehat{\mathcal A}_w\) as well. For the lower bound \ref{I:quasi} takes the place of (I6).
\end{proof}

\section{Multiple SLE with more marked points}\label{sec:sle}

\subsection{The additional points}

We use Section~3 of \cite{PeiA} with \(N=j\). Let \(W\) be a simply connected domain which contains \(0\), with distinct prime ends \(x_1,\dots,x_{2j}\) in counterclockwise order, called marks. For a link pattern \(\alpha\in\LP_j\) let \(P_\alpha\) be the law of the multiple \(\SLE_\kappa\) in \(W\) whose \(j\) curves join the marks according to \(\alpha\), and \(\cZ_\alpha\) its partition function \cite[Proposition~5]{PeiA}. In the unit disk \(\D\) with marks \(e^{i\theta_k}\) put
\[
s_{ik}=\sin\tfrac{\theta_k-\theta_i}2,\quad c_{ik}=\cot\tfrac{\theta_k-\theta_i}2,\quad h=\frac{6-\kappa}{2\kappa},\quad
\cR_i=\frac\kappa2\partial_i^2+\sum_{k\ne i}\Bigl(c_{ik}\partial_k-\frac h{2s_{ik}^2}\Bigr).
\]
Let \(0\le f\le2j\) and let \(I\subset\{1,\dots,2j\}\) have \(f\) elements. For \(g\in I\) let \(y_g=e^{i\theta^*_g}\) be a point between \(x_g\) and \(x_{g+1}\). We write \(\mathbf y=(y_g)_{g\in I}\) and \(\beta=\beta_{j,f}\). Set
\[
\widetilde\Psi(\theta,\theta^*)=\prod_{i<k}|2s_{ik}|^{\frac2\kappa}\,\prod_{g\in I}\prod_{k=1}^{2j}\Bigl|2\sin\tfrac{\theta_k-\theta^*_g}2\Bigr|^{\frac{\kappa-4}\kappa}\prod_{\substack{g,g'\in I\\g<g'}}\Bigl|2\sin\tfrac{\theta^*_g-\theta^*_{g'}}2\Bigr|^{\frac{(\kappa-4)^2}{2\kappa}},\qquad
\widetilde G_\alpha=\frac{\widetilde\Psi}{\cZ_\alpha}.
\]
\(\cZ_\alpha\) does not depend on \(\theta^*\). The function \(\widetilde G_\alpha\) is positive, continuous and invariant under rotations. For a general domain \(W\) with \(0\in W\) it is defined through the conformal map to \(\D\) which fixes \(0\), and we write \(\widetilde G_\alpha(W;x,\mathbf y)\). Since \(\kappa>4\), the additional factors are bounded, and \cite[Lemma~7]{PeiA} gives
\begin{equation}\label{eq:Gbound}
\widetilde G_\alpha\le C,
\end{equation}
where \(C\) depends only on \(j\) and \(\kappa\).

\begin{lemma}\label{le:identity}
Let \(\widetilde\cR_i=\cR_i+\sum_{g\in I}\cot\frac{\theta^*_g-\theta_i}2\,\partial_{\theta^*_g}\). Then \(\widetilde\cR_i\widetilde\Psi=-\widetilde\lambda\widetilde\Psi\) for \(1\le i\le2j\), with \(\widetilde\lambda=\frac{(4j+f(\kappa-4))^2-4}{8\kappa}\). Moreover \(\widetilde\lambda-\lambda_1=\beta\), where \(\lambda_1=\frac{(\kappa-6)(\kappa-2)}{8\kappa}\).
\end{lemma}

\begin{proof}
Consider points \(\theta_k\) with charges \(q_k\), where \(q_i=2\), and \(\Psi=\prod_{a<b}|2s_{ab}|^{q_aq_b/(2\kappa)}\). Put \(h_k=q_k(q_k+4-\kappa)/(4\kappa)\). This is \(h\) for \(q_k=2\) and \(0\) for \(q_k=\kappa-4\). So the claim concerns the operator \(\frac\kappa2\partial_i^2+\sum_{k\ne i}\bigl(c_k\partial_k-\frac{h_k}{2s_{ik}^2}\bigr)\) with \(c_k=c_{ik}\), for charges \(2\) at the marks and \(\kappa-4\) at the points \(y_g\). All sums are over indices different from \(i\). We have
\[
\partial_i\log\Psi=-\frac1{2\kappa}\sum_kq_kc_k,\quad \partial_i^2\log\Psi=-\frac1{4\kappa}\sum_kq_k(1+c_k^2),\quad
\partial_k\log\Psi=\frac{q_k}{2\kappa}c_k+\sum_{l\ne k}\frac{q_kq_l}{4\kappa}\cot\tfrac{\theta_k-\theta_l}2 .
\]
With the identity
\begin{equation}\label{eq:cot}
\cot\tfrac{\theta_k-\theta_l}2\,(c_k-c_l)=-(1+c_kc_l)
\end{equation}
the operator applied to \(\Psi\) and divided by \(\Psi\) is
\[
-\frac18\sum_kq_k(1+c_k^2)+\frac1{8\kappa}\Bigl(\sum_kq_kc_k\Bigr)^2+\frac1{2\kappa}\sum_kq_kc_k^2-\sum_{k<l}\frac{q_kq_l}{4\kappa}(1+c_kc_l)-\sum_k\frac{h_k}2(1+c_k^2).
\]
The mixed products cancel. The coefficient of \(c_k^2\) is \(-\frac{q_k}8+\frac{q_k^2}{8\kappa}+\frac{q_k}{2\kappa}-\frac{q_k(q_k+4-\kappa)}{8\kappa}=0\). With \(p=\sum_kq_k\) the constant is
\[
-\frac1{8\kappa}\Bigl(\kappa p+p^2-\sum_kq_k^2+\sum_kq_k(q_k+4-\kappa)\Bigr)=-\frac{p^2+4p}{8\kappa}=-\frac{(p+2)^2-4}{8\kappa}.
\]
Here \(p+2=4j+f(\kappa-4)\). The last claim follows from \((\kappa-6)(\kappa-2)+4=(\kappa-4)^2\).
\end{proof}

Let \(\cl{Q_s}\subset W\). The \(i\)-th \emph{strand} is the curve from \(x_i\), stopped when it first hits \(\cl{Q_s}\) if it does so. As in \cite[Section~3.3]{PeiA} we explore the strands one after another. A mark is lost if it is swallowed or hit, as defined there. We say that \(y_g\) is \emph{lost} if it is hit by a strand or is no longer on the boundary of the component of the unexplored domain which contains \(0\). Let \(\mathcal S_{\mathbf y}\) be the event that all strands hit \(\cl{Q_s}\) and neither a mark nor one of the points \(y_g\) is lost. On \(\mathcal S_{\mathbf y}\) let \(W^{\mathrm{fin}}\) be the component containing \(0\) at the end, with the tips \(w_1,\dots,w_{2j}\) as marks. Then the \(y_g\) are prime ends of \(W^{\mathrm{fin}}\).

\begin{proposition}\label{pr:exact}
Let \(\cl{Q_s}\subset W\), and let \(E_\alpha\) be the expectation with respect to \(P_\alpha\). Then
\begin{equation}\label{eq:exact}
E_\alpha\Bigl[\1_{\mathcal S_{\mathbf y}}\Bigl(\frac{\CR(W)}{\CR(W^{\mathrm{fin}})}\Bigr)^{\beta}\,\widetilde G_\alpha(W^{\mathrm{fin}};w,\mathbf y)\Bigr]=\widetilde G_\alpha(W;x,\mathbf y).
\end{equation}
\end{proposition}

\begin{proof}
We follow the proof of \cite[Proposition~8]{PeiA}. By the Markov property it is enough to consider the exploration of one strand \(i\), in \(\D\). We use the notation there: \(\tau\) is the time at which the strand hits \(\cl{Q_s}\), \(\Theta_t\) are the images of the marks and of the tip, \(\mathbf Q\) is the law of the chordal \(\SLE_\kappa\) from \(x_i\) to its partner \(x_b\), \(L_t/L_0\) is the density of \(P_\alpha\) with respect to \(\mathbf Q\), and \(S=|2s_{ib}|^{-2h}\). Until \(y_g\) is lost, its image \(e^{iy^g_t}\) satisfies \(dy^g_t=\cot\frac{y^g_t-\Theta^i_t}2\,dt\). Write \(y_t=(y^g_t)_{g\in I}\). By Lemma~\ref{le:identity} and \cite[(11)]{PeiA}, which holds in the same way with the additional variables,
\[
Y_t=e^{\beta t}\prod_{k\ne i,b}|g_t'(e^{i\theta_k})|^h\,\frac{\widetilde\Psi(\Theta_t,y_t)}{S(\Theta_t)}
\]
is a local martingale under \(\mathbf Q\) until a mark or one of the \(y_g\) is lost, and \(M_t=Y_t/L_t=e^{\beta t}\,\widetilde G_\alpha(\Theta_t,y_t)\). There are no derivatives at the \(y_g\), because their weight is zero.

Put \(q_k=2\) for the marks and \(q_k=\kappa-4\) for the points \(y_g\), and let
\[
\Phi=-\sum_{k\ne i}\log|s_{ik}|-\sum_{k<l;\ k,l\ne i}\frac{q_k+q_l}2\log|s_{kl}|\ge0,
\]
where \(k\) and \(l\) run over the other marks and the points \(y_g\). One of these points is lost exactly when \(\Phi(\Theta_t,y_t)\to\infty\). Let \(\sigma_m\) be the first time at which \(\Phi\ge m\). The set \(\{\Phi\le m\}\) is compact up to rotations, so \(M_{t\wedge\sigma_m\wedge\tau}\) is a bounded martingale under \(P_\alpha\). Let \(\widetilde P\) have the density \(M_{\sigma_m\wedge\tau}/M_0\) with respect to \(P_\alpha\). Under \(\widetilde P\) the drift of \(\Theta^i\) is \(\kappa\,\partial_i\log\widetilde\Psi=-\frac12\sum_kq_kc_k\), and by \eqref{eq:cot} the drift of \(\Phi\) is
\begin{align*}
&\frac\kappa8\sum_k(1+c_k^2)-\frac14\Bigl(\sum_kq_kc_k\Bigr)\Bigl(\sum_kc_k\Bigr)-\frac12\sum_kc_k^2+\sum_{k<l}\frac{q_k+q_l}4(1+c_kc_l)\\
&\qquad=\mathrm{const}+\sum_k\Bigl(\frac\kappa8-\frac{q_k}4-\frac12\Bigr)c_k^2 .
\end{align*}
The coefficient of \(c_k^2\) is \(\frac\kappa8-1<0\) for a mark and \(\frac12-\frac\kappa8<0\) for a point \(y_g\). So the drift is bounded from above, and since \(\tau\) is bounded, \(\widetilde P(\sigma_m\le\tau)\to0\) as \(m\to\infty\). Hence no mass is lost, and the rest of the proof is as in \cite{PeiA}.
\end{proof}

\subsection{Separated tips}

\begin{lemma}\label{le:gaps}
Let \(0<\nu\le1\) and \(Q_{2s}\subset W\). Let \(\mathcal S_{\nu,\mathbf y}\) be the event that all \(2j\) strands hit \(\cl{Q_s}\), in points \(w_1,\dots,w_{2j}\), that for \(i\ne k\) the Euclidean distance of \(w_i\) from the \(k\)-th strand is at least \(\nu s\), and that in the coordinate of the disk every \(y_g\) has a neighbourhood in \(\cl\D\) which does not meet the strands and whose points in \(\D\) belong to the image of \(W^{\mathrm{fin}}\), the component containing \(0\) of the complement of the strands in \(W\). Then \(P_\alpha(\mathcal S_{\nu,\mathbf y}\setminus\mathcal S_{\mathbf y})=0\), and on \(\mathcal S_{\nu,\mathbf y}\) we have \(\CR(W^{\mathrm{fin}})\le4\sqrt2\,s\) and \(\widetilde G_\alpha(W^{\mathrm{fin}};w,\mathbf y)\ge c(\nu)\), where \(c(\nu)>0\) depends only on \(\nu\), \(j\) and \(\kappa\).
\end{lemma}

\begin{proof}
The tips have distance at least \(\nu s\) from each other. So by \cite[Lemma~9]{PeiA} and its proof no mark is lost, the bound for the conformal radius holds, and the harmonic measure from \(0\) of the arc of \(\partial W^{\mathrm{fin}}\) between two consecutive tips is at least some \(c_0(\nu)>0\). By assumption no \(y_g\) is lost, for any order of the exploration. Let \(g\in I\) and \(y=y_g\). We show that the arcs \((w_g,y)\) and \((y,w_{g+1})\) of \(\partial W^{\mathrm{fin}}\) have harmonic measure at least \(c_1(\nu)>0\). There is at most one of the additional points between two consecutive tips. So all gaps between neighbouring points among the tips and the \(y_g\) are bounded from below, and the claim follows, because \(\widetilde G_\alpha\) is continuous, positive and invariant under rotations.

By symmetry we consider \((w_g,y)\). Let \(D=W^{\mathrm{fin}}\) and \(\varrho_0=\nu s/8\). The circle of radius \(\varrho_0\) around \(w_g\) has one arc outside \(\cl{Q_s}\). One end of this arc is on the part of \(\partial Q_s\) which follows \(w_g\) in counterclockwise direction. This part contains no tip up to distance \(\nu s\) from \(w_g\). Let \(\gamma\) be the path which goes from \(0\) straight to this end, then along the arc, and then a bit further along the circle into \(Q_s\). With a probability which is bounded from below by a constant that depends only on \(\nu\), a Brownian motion from \(0\) follows \(\gamma\) up to an error that is small compared with \(\varrho_0\). The strand \(g\) joins \(\partial W\), which is outside \(Q_{2s}\), with \(w_g\), and it is outside \(\cl{Q_s}\) except for its end. So the Brownian path meets it at the latest while it follows the circle, and it leaves \(D\) at a point \(z\in\partial D\) with \(|z-w_g|\le\nu s/2\). By assumption \(z\) belongs to the strand \(g\). As in the proof of \cite[Lemma~9]{PeiA}, after its last visit to the disk of radius \(s/10\) around \(0\) the path does not meet the segments from \(0\) to the tips \(w_g\) and \(w_{g+1}\) before it leaves \(D\). So it leaves \(D\) through the arc between \(w_g\) and \(w_{g+1}\). It remains to show that \(z\) is not in the arc \((y,w_{g+1})\).

Explore the strand \(g\) last, and let \(D'\) be the component containing \(0\) before this. The points \(x_g\), \(y\) and \(w_{g+1}\) are on its boundary, in this order. Map \(D'\) to the disk and denote images by a hat. Let \(c\) be a simple path from \(\hat y\) to \(\hat w_{g+1}\) in the image \(\hat D\) of \(D\), except for its ends. It divides the disk into two parts. The image \(\hat g\) of the strand does not meet \(c\), because it is disjoint from \(\hat D\), does not hit \(\hat y\), and does not hit \(\hat w_{g+1}\). It is connected and contains \(\hat x_g\). So it is contained in the closure of one of the two parts and does not meet the closure of the other one, which contains the arc \((\hat y,\hat w_{g+1})\) of the circle. So the arc of \(\partial D\) from \(y\) to \(w_{g+1}\) is also an arc of \(\partial D'\). It consists of points of \(\partial W\) and of strands other than \(g\). None of these points is within \(\nu s/2\) of \(w_g\). So \(z\) is not in this arc.
\end{proof}

\begin{proposition}\label{pr:sle}
\begin{enumerate}[label=(\roman*)]
\item If \(Q_{2s}\subset W\), then \(P_\alpha(\mathcal S_{\nu,\mathbf y})\le C(\nu)\,(s/\CR(W))^{\beta}\), where \(C(\nu)\) depends only on \(\nu\), \(j\) and \(\kappa\).
\item If \(\cl{Q_s}\subset W\), then \(P_\alpha(\mathcal S_{\mathbf y})\ge C^{-1}\,\widetilde G_\alpha(W;x,\mathbf y)\,(s/\CR(W))^{\beta}\), with \(C\) from \eqref{eq:Gbound}.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) follows from \eqref{eq:exact}, Lemma~\ref{le:gaps} and \eqref{eq:Gbound}, and (ii) from \eqref{eq:exact}, \eqref{eq:Gbound} and \(\CR(W^{\mathrm{fin}})\ge s\).
\end{proof}

\section{The upper bound for the loops}\label{sec:upper}

\subsection{Induction over the charges}\label{sec:induction}

Let \(\mathcal C\) be the set of all numbers \(4j+f(\kappa-4)\) with \(j\ge1\) and \(0\le f\le2j\). It has finitely many elements below any given number. Put \(\beta(c)=(c^2-(\kappa-4)^2)/(8\kappa)\). So \(\beta(4j+f(\kappa-4))=\beta_{j,f}\), and \(\beta(4j)=A_{2j}\). If \(\chi(s,t)>0\), then \(\chi(s,t)\in\mathcal C\). We show the following.

\begin{proposition}\label{pr:charge}
For every \(c\in\mathcal C\) there is \(C\) such that \(\Prob(\chi(a,b)\ge c)\le C(a/b)^{\beta(c)}\) for all \(0<a<b\).
\end{proposition}

This contains the upper bound in Theorem~\ref{th:cle}. Fix \(c_0\in\mathcal C\), let \(c_0<c_1<c_2<\cdots\) be the elements of \(\mathcal C\) from \(c_0\) on, and put
\[
\mu_n=\beta(c_0)+\tfrac12(1-2^{-n})\bigl(\beta(c_1)-\beta(c_0)\bigr).
\]
Then \(\mu_0=\beta(c_0)\), \(\mu_n<\mu_{n+1}\), and \(\mu_n\le\beta(c_n)\). We claim that for every \(n\ge0\) there is \(C\) with
\begin{equation}\label{eq:mu}
\Prob(\chi(a,b)\ge c_n)\le C\Bigl(\frac ab\Bigr)^{\mu_n}\qquad(0<a<b).
\end{equation}
For \(n=0\) this is the proposition. As \(\chi(a,b)\le(\kappa-2)X(a,b)\), \eqref{eq:even} shows that \eqref{eq:mu} holds for all large \(n\). Now let \(n\ge0\), and assume \eqref{eq:mu} for \(n+1\). In the rest of this section we write \(c=c_n\), \(c^+=c_{n+1}\), \(\mu=\mu_n\) and \(\mu^+=\mu_{n+1}\), so \(\mu<\mu^+\), \(\mu\le\beta(c)\) and
\begin{equation}\label{eq:plus}
\Prob(\chi(a,b)\ge c^+)\le C\Bigl(\frac ab\Bigr)^{\mu^+}\qquad(0<a<b),
\end{equation}
and prove \eqref{eq:mu} for \(n\).

\subsection{Free gaps}\label{sec:free}

As in \cite[Section~5]{PeiA} fix \(\vartheta\in(\frac12,1)\), and put \(s_k=\vartheta2^{-k}\) and \(N_k=\frac12X(s_k,\vartheta)\) for \(k\ge1\). So \(N_1\ge N_2\ge\cdots\). Almost surely \(\vartheta\) and the \(s_k\) are not in \(\mathcal E\). Let \(\cF_k\) be generated by the collection \(\Gamma^{(k)}_{\mathrm{out}}\) of all maximal arcs of loops of \(\Gamma\) which are disjoint from \(Q_{s_k}\) and meet the complement of \(Q_\vartheta\), whole loops included. Then \(\cF_k\subset\cF_{k+1}\). Let \(W_k\) be the component containing \(Q_{s_k}\) of the complement of the closure of the union of these arcs. Its marks are the tips of the \((s_k,\vartheta)\)-strands. By \cite[Lemma~12]{PeiA}, given \(\cF_k\) and \(N_k=N\), the rest of the loops through the marks has in \(W_k\) the law \(\sum_\alpha p_\alpha P_\alpha\), and \(N_1,\dots,N_k\) are \(\cF_k\)-measurable. The \((s_k,\vartheta)\)-strands are contained in the arcs in \(\Gamma^{(k)}_{\mathrm{out}}\), so \(\chi(s_k,\vartheta)\) is \(\cF_k\)-measurable as well.

From here to the end of Section~\ref{sec:recursion} we fix \(j\ge1\) and \(0\le f\le2j\) with \(4j+f(\kappa-4)=c\).

Let \(N_k=N_m=j\) for some \(k\le m\). Then the strands from all \(2j\) marks of \(W_k\) hit \(\cl{Q_{s_m}}\). They are parts of the \(2j\) different \((s_m,\vartheta)\)-strands, and \(W_m\) is the component containing \(0\) of \(W_k\) without these strands. The marks divide the prime ends of \(W_k\) into \(2j\) open arcs, called \emph{gaps}. Let \(\varphi_k:W_k\to\D\) be conformal with \(\varphi_k(0)=0\). By the definition of the laws \(P_\alpha\) the strands are images of curves in \(\cl\D\), and these curves spend no time interval on the circle. The map \(\varphi_k^{-1}\) extends continuously to \(\cl\D\). Indeed, the closure of the union of the arcs in \(\Gamma_{\mathrm{out}}^{(k)}\) consists of the complement of \(Q_\vartheta\) and of arcs in \(\cl{Q_\vartheta}\) which meet \(\partial Q_\vartheta\), and only finitely many of these have a diameter larger than a given number. So it is a locally connected continuum in the sphere, and the components of the complement of such a set have locally connected boundaries. Hence, if the curve of a strand in \(\cl\D\) contains a point \(\zeta\) of the circle, then the strand contains \(\varphi_k^{-1}(\zeta)\). We identify prime ends of \(W_k\) with points of the circle, and denote images under \(\varphi_k\) by a hat.

A point \(y\) of a gap of \(W_k\) \emph{survives until \(m\)} if \(\hat y\) has a neighbourhood in \(\cl\D\) which does not meet the strands, stopped on \(\cl{Q_{s_m}}\), and whose points in \(\D\) belong to \(\varphi_k(W_m)\). Let \(T_{k,m}\) be the event that \(N_k=N_m=j\) and that at least \(f\) gaps of \(W_k\) contain a point which survives until \(m\). For \(f=0\) the second condition is empty. We use two facts.
\begin{enumerate}[label=(\alph*)]
\item\label{f:mono} If \(k\le l\le m\), then \(T_{k,m}\subset T_{k,l}\cap T_{l,m}\). Indeed \(N_l=j\) and \(W_m\subset W_l\subset W_k\). If \(y\) survives until \(m\), it survives until \(l\). So it is also a prime end of \(W_l\), not a mark, and survives until \(m\) from \(W_l\). Points in different gaps of \(W_k\) are in different gaps of \(W_l\), because they are separated by the strands.
\item\label{f:free} If \(N_k=N_m=j\) and \(F(s_m,\vartheta)\ge f\), then \(T_{k,m}\) occurs. To see this, let \(\gamma\) be a free path for \((s_m,\vartheta)\). It starts at a point of \(\partial Q_{s_m}\) which is not a tip, so it starts in \(W_m\), and it ends on \(\partial Q_\vartheta\), outside \(W_m\subset Q_\vartheta\). Let \(z\) be its first point on \(\partial W_m\). The points of \(\partial W_m\) are on \(\partial W_k\) or on the strands, and \(\gamma\) does not meet the \((s_m,\vartheta)\)-strands. So \(z\in\partial W_k\), and \(z\) has a positive distance from the strands. The part of \(\gamma\) before \(z\) defines a prime end \(y\) of \(W_k\). If a strand contained \(\hat y\), it would contain \(\varphi_k^{-1}(\hat y)=z\). So \(\hat y\) has a neighbourhood which the strands do not meet, and its points in \(\D\) belong to \(\varphi_k(W_m)\), because the end of \(\hat\gamma\) does. In particular \(y\) is not a mark. So \(y\) survives until \(m\). If \(\gamma\) is between two consecutive \((s_m,\vartheta)\)-strands, then \(y\) is in the gap between the two corresponding marks. So free paths in different gaps give points in different gaps of \(W_k\).
\end{enumerate}

For \(n\ge0\) let \(K_n\) be the smallest number such that for every \(k\ge1\), almost surely on \(\{N_k=j\}\),
\begin{equation}\label{eq:K}
\Prob(T_{k,k+n}\mid\cF_k)\le K_n .
\end{equation}
So \(K_n\le1\). By \ref{f:mono}, and since \(T_{k,l}\) is \(\cF_l\)-measurable, \eqref{eq:K} can be used again after every step.

\begin{proposition}\label{pr:K}
There is \(C\) with \(K_n\le C\,2^{-n\mu}\) for all \(n\ge0\).
\end{proposition}

\begin{proof}[Proof of \eqref{eq:mu} for \(n\) from Proposition~\ref{pr:K}]
By scaling and Lemma~\ref{le:charge}(i) it is enough to bound \(\Prob(\chi(s_m,\vartheta)\ge c)\) for \(m\ge1\). By \eqref{eq:plus} the probability that \(\chi(s_m,\vartheta)\ge c^+\) is at most \(C2^{-m\mu^+}\). If \(\chi(s_m,\vartheta)=c\), then \(j=N_m\) and \(f=F(s_m,\vartheta)\) satisfy \(4j+f(\kappa-4)=c\), and there are finitely many such pairs. Fix one of them, and let \(k\) be the smallest index with \(N_k=j\). By \ref{f:free} \(T_{k,m}\) occurs.

Let \(k\ge2\), so \(N_{k-1}\ge j+1\). We show that \(\chi(s_{k-1},\vartheta)\ge c^+\). Every \((s_m,\vartheta)\)-strand contains exactly one \((s_{k-1},\vartheta)\)-strand, since it starts on \(\partial Q_\vartheta\) and does not return there. Let \(O\) be the set of these \(2j\) strands. Let \(e\) be another \((s_{k-1},\vartheta)\)-strand. Follow the loop of \(e\) from the outer end of \(e\) along \(e\) until it returns to \(\partial Q_\vartheta\). Before this it does not hit \(\cl{Q_{s_m}}\), since otherwise \(e\) would be contained in an \((s_m,\vartheta)\)-strand. This part of the loop contains exactly two \((s_{k-1},\vartheta)\)-strands, and it lies between two consecutive \((s_m,\vartheta)\)-strands. So the number \(n_i\) of the other \((s_{k-1},\vartheta)\)-strands in the \(i\)-th sector of the complement of \(O\) is even, and \(\sum_in_i\ge2\). A sector with \(n_i=0\) which contains a free path for \((s_m,\vartheta)\) also contains one for \((s_{k-1},\vartheta)\). A sector with \(n_i\ge2\) contributes at least \(2n_i\ge4>\kappa-4\) to \(\chi(s_{k-1},\vartheta)\). So \(\chi(s_{k-1},\vartheta)\ge4j+f(\kappa-4)+4-(\kappa-4)>c\).

The event \(\{\chi(s_{k-1},\vartheta)\ge c^+\}\) is in \(\cF_{k-1}\subset\cF_k\). So the probability that \(N_m=j\), \(F(s_m,\vartheta)=f\) is at most
\[
K_{m-1}+\sum_{k=2}^mK_{m-k}\,\Prob(\chi(s_{k-1},\vartheta)\ge c^+)
\le C'2^{-m\mu}\Bigl(1+\sum_{k\ge2}2^{k\mu-(k-1)\mu^+}\Bigr),
\]
and the sum is finite, because \(\mu<\mu^+\).
\end{proof}

\subsection{Estimates given the outside}

\begin{lemma}\label{le:given}
Let \(k\ge1\).
\begin{enumerate}[label=(\roman*)]
\item Let \(Z\) be a finite set which is not random, \(i\ge1\), \(0<a<b\), and \(Q_b(z)\subset Q_{s_k/2}\) for all \(z\in Z\). Then almost surely \(\Prob(X_z(a,b)\ge2i\text{ for some }z\in Z\mid\cF_k)\le C|Z|(a/b)^{A_{2i}}\), where \(C\) depends only on \(i\) and \(q\).
\item If \(0<a<b\le s_k/2\), then almost surely \(\Prob(\chi(a,b)\ge c^+\mid\cF_k)\le C(a/b)^{\mu^+}\), where \(C\) does not depend on \(a\), \(b\) and \(k\).
\item Let \(\mathcal N_{k+1}(\nu)\) be the event that some \((s_{k+1},\vartheta)\)-strand has its tip at distance less than \(\nu s_{k+1}\) from another \((s_{k+1},\vartheta)\)-strand. There is a function \(\varepsilon(\nu)\), depending only on \(q\), with \(\varepsilon(\nu)\to0\) as \(\nu\to0\), such that \(\Prob(\mathcal N_{k+1}(\nu)\mid\cF_k)\le\varepsilon(2\nu)\) almost surely.
\end{enumerate}
\end{lemma}

\begin{proof}
Let \(\Gamma_\delta\to\Gamma\) almost surely, and let \(\Gamma_{\mathrm{out},\delta}\) be defined for \(\Gamma_\delta\) as \(\Gamma_{\mathrm{out}}^{(k)}\) for \(\Gamma\). Then \(\Gamma_{\mathrm{out},\delta}\to\Gamma_{\mathrm{out}}^{(k)}\) almost surely, in the metric of (I1), which is defined in the same way for collections of loops and arcs. To see this, consider the finitely many loops of \(\Gamma\) with diameter larger than a given \(\varepsilon>0\). As \(s_k,\vartheta\notin\mathcal E\), the parameter intervals of the arcs in question converge as in \cite[Lemma~4]{PeiA}, and a loop that is disjoint from \(Q_{s_k}\) or meets the complement of \(Q_\vartheta\) has the same property for small \(\delta\), and conversely. The other loops can be left unmatched. Moreover \(\Gamma_{\mathrm{out},\delta}\) is determined by the states of the edges whose tiles are not contained in \(Q_{s_k}\).

(i) Let \(O\) be the event in question, and \(\psi\ge0\) a bounded continuous function on the space of collections. Let \(a<a_1<a_2<b_2<b_1<b\). If \(O\) occurs, then for small \(\delta\) there are at least \(2i\) crossings of \(Q_{b_1}(z)\setminus\cl{Q_{a_1}(z)}\) by loops of \(\Gamma_\delta\) for some \(z\in Z\). Call this event \(O_{\delta,z}\). It depends only on edges in a box of radius slightly smaller than \(s_k/2\). So by the mixing bound (I3)
\[
\E[\psi(\Gamma_{\mathrm{out}}^{(k)})\1_O]\le\liminf_{\delta\to0}\E\Bigl[\psi(\Gamma_{\mathrm{out},\delta});\bigcup_{z\in Z}O_{\delta,z}\Bigr]\le C_{\mathrm{mix}}\sum_{z\in Z}\limsup_{\delta\to0}\phi_\delta(O_{\delta,z})\;\E[\psi(\Gamma_{\mathrm{out}}^{(k)})] .
\]
By \cite[(4)]{PeiA} and translation invariance the upper limit is at most \(\Prob(X_0(a_2,b_2)\ge2i)\le C(a_2/b_2)^{A_{2i}}\). Let \(a_2\to a\) and \(b_2\to b\). As this holds for all \(\psi\), the claim follows.

(ii) We use the finite set \(\mathcal W=\mathcal W_{c^+}\) of Lemma~\ref{le:charge}(iii). Let \(a<a_1<a_2<b_2<b_1<b\). If \(\chi(a,b)\ge c^+\), then almost surely one of the events \(\mathcal V_w(a,b)\) with \(w\in\mathcal W\) occurs. So by Lemma~\ref{le:arms}(i) for small \(\delta\) one of the events \(\mathcal A^\delta_w(a_1,b_1)\) and \(\mathcal A^\delta_{\bar w}(a_1,b_1)\) with \(w\in\mathcal W\) occurs. They depend only on edges in a box of radius slightly smaller than \(s_k/2\). As in (i), the mixing bound (I3) and Lemma~\ref{le:arms}(ii) give
\[
\E[\psi(\Gamma_{\mathrm{out}}^{(k)});\chi(a,b)\ge c^+]\le2C_{\mathrm{mix}}\sum_{w\in\mathcal W}\Prob(\chi(a_2,b_2)\ge\chi_w)\;\E[\psi(\Gamma_{\mathrm{out}}^{(k)})],
\]
because \(\chi_{\bar w}=\chi_w\). As \(\chi_w\ge c^+\) for \(w\in\mathcal W\), the claim follows from \eqref{eq:plus} with \(a_2\to a\) and \(b_2\to b\).

(iii) Put \(s=s_{k+1}\), so \(Q_{2s}=Q_{s_k}\). Let \(\mathcal N'_\delta(s,\nu)\) be the event that there are two arcs of loops of \(\Gamma_\delta\) with disjoint parameter intervals, which start on \(\partial Q_{3s/2}\) and do not meet \(\cl{Q_s}\) before their ends, such that the first one ends at a point \(w\in\partial Q_s\), and the second one at a point at distance at most \(\nu s\) from \(w\). The proof of \cite[Lemma~11]{PeiA} shows that the conditional probability of \(\mathcal N'_\delta(s,\nu)\), given the states of all edges whose tiles are not contained in \(Q_{2s}\), is at most \(\varepsilon(\nu)\) for small \(\delta\). In fact, if \(w\) is close to a corner of \(Q_s\), only the first arc is used there. Otherwise both arcs end in the box \(\cl{Q_{2\nu s}(w_0)}\) used there, start outside \(Q_{s/2}(w_0)\), and are outside \(\cl{Q_s}\) before their ends, and this is all that is used. Now let \(\mathcal N_{k+1}(\nu)\) occur, with the tip \(w\) of the strand \(L\) and a point \(v\) of another strand \(L'\) with \(|v-w|<\nu s\). We can assume \(\nu<\frac12\), so \(v\in Q_{3s/2}\). The part of \(L\) after its last point on \(\partial Q_{3s/2}\), and the part of \(L'\) from its last point on \(\partial Q_{3s/2}\) before \(v\) to \(v\), are two such arcs. The strands converge uniformly, so \(\mathcal N'_\delta(s,2\nu)\) occurs for small \(\delta\). The claim follows as in (i).
\end{proof}

\subsection{Finitely many points}\label{sec:net}

Fix integers \(3\le r<r'\) and a small number \(d>0\), to be chosen later. Let \(k\ge1\), \(l=k+r\), \(l'=k+r'\) and \(m>l'\), and suppose that \(N_k=N_m=j\). So \(N_k=\cdots=N_m=j\). In this subsection the \emph{strands} are those from the marks of \(W_l\), stopped on \(\cl{Q_{s_m}}\).

\paragraph{The net.} In the coordinate \(\varphi_l\) choose finitely many points in each gap of \(W_l\), at least one, which together with the marks divide the circle into closed arcs of length at most \(2\pi d\). At most \(1/d+4j\) points are needed, and they can be chosen as \(\cF_l\)-measurable functions. We call them the \emph{net}, and the closed arcs the \emph{pieces}. So there is no mark in the interior of a piece.

\paragraph{A short crosscut for each piece.} Let \(J\) be a piece and \(\zeta_J\in J\), and let \(k_\rho=\{\zeta\in\D:|\zeta-\zeta_J|=\rho\}\). For \(\rho\in(2\pi d,\frac12)\) the arc \(k_\rho\) separates \(J\) from \(0\) in \(\cl\D\). Let \(\Lambda(\rho)\) be the length of \(\varphi_l^{-1}(k_\rho)\) in the metric \(s_k(s_k^2+|x|^2)^{-1}|dx|\). The plane has area \(\pi\) in this metric. By the Cauchy--Schwarz inequality \(\Lambda(\rho)^2\le\pi\rho\,\frac{d}{d\rho}\mathrm{area}\bigl(\varphi_l^{-1}(\{\zeta\in\D:|\zeta-\zeta_J|<\rho\})\bigr)\), so \(\int\Lambda(\rho)^2\frac{d\rho}\rho\le\pi^2\). Hence there is \(\rho\in(2\pi d,\frac12)\) with \(\Lambda(\rho)\le\pi(\log\frac1{4\pi d})^{-1/2}\). We fix such a \(\rho\) as an \(\cF_l\)-measurable function and put \(c_J=\varphi_l^{-1}(k_\rho)\). As its length is finite, it has two end points on \(\partial W_l\). In \(Q_{s_k}\) the metric is at least \(|dx|/(3s_k)\). So if \(d\) is small and \(\cl{c_J}\) meets \(\cl{Q_{s_{k+2}}}\), then \(c_J\subset Q_{s_k}\), and its Euclidean diameter is at most \(\varepsilon_ds_k\) with \(\varepsilon_d=3\pi(\log\frac1{4\pi d})^{-1/2}\to0\) as \(d\to0\). We take \(d\) so small that \(\varepsilon_ds_k\le s_l/100\). Then no \(c_J\) meets \(\cl{Q_{s_l/2}}\), because its end points are outside \(Q_{s_l}\subset W_l\). In particular \(c_J\) does not meet \(\cl{Q_{s_{l'}}}\).

\paragraph{Bad events.}
\begin{itemize}
\item \(R_i\), for \(l\le i<m\): some strand hits \(\partial Q_{s_{k+2}}\) after it has hit \(\cl{Q_{s_i}}\) for the first time and before it hits \(\cl{Q_{s_{i+1}}}\).
\item \(R'_i\), for \(l'\le i<m\): some strand hits \(\partial Q_{s_l}\) after it has hit \(\cl{Q_{s_i}}\) for the first time and before it hits \(\cl{Q_{s_{i+1}}}\).
\item \(B\): there are a piece \(J\) and two different strands which, before they hit \(\cl{Q_{s_{l'}}}\), stay in \(Q_{s_{k+2}}\) and meet \(\cl{c_J}\).
\end{itemize}
On \(\{N_{i+1}=j\}\) the events \(R_i\) and \(R_i'\) are determined by \(\cF_{i+1}\), and on \(\{N_{l'}=j\}\) the event \(B\) is determined by \(\cF_{l'}\).

\begin{lemma}\label{le:return}
Let \(p\le i\) and let \(s_i<u\le s_p\). Suppose that \(T_{p,i+1}\) occurs and that a strand from a mark of \(W_p\) hits \(\partial Q_u\) after it has hit \(\cl{Q_{s_i}}\) for the first time and before it hits \(\cl{Q_{s_{i+1}}}\). Then \(\chi(s_i,u)\ge c+4\).
\end{lemma}

\begin{proof}
Consider the \(2j\) strands from the marks of \(W_p\), stopped on \(\cl{Q_{s_{i+1}}}\), with tips \(w_1,\dots,w_{2j}\), and let \(O\) be the set of all \((s_i,u)\)-strands contained in them. Every one of the \(2j\) strands contains at least one element of \(O\), and the strand in the assumption contains at least three. So \(|O|\ge2j+2\).

Let \(y\) be a point in the gap between the marks \(x_g\) and \(x_{g+1}\) of \(W_p\) which survives until \(i+1\). There is a path in \(W_{i+1}\) from \(0\) to \(y\). It does not meet the strands. The part \(\gamma\) of it after its last visit to \(\cl{Q_{s_{i+1}}}\) starts on \(\partial Q_{s_{i+1}}\) between the tips \(w_g\) and \(w_{g+1}\), because it ends between the marks \(x_g\) and \(x_{g+1}\) and does not cross the strands. Take such a path for each of \(f\) gaps which contain a surviving point. They are disjoint, since they are separated by the strands. As in the proof of Lemma~\ref{le:charge}(i), from each strand and each path, followed from \(\partial Q_{s_{i+1}}\) outwards, take the main crossing of the region between \(\partial Q_{s_i}\) and \(\partial Q_u\). (The curves reach \(\partial Q_u\), since \(Q_u\subset W_p\).) The cyclic order of the curves is kept. The main crossings of the paths do not meet \(O\), and any two of them are separated on both sides by a main crossing in \(O\). So they are in different sectors of the complement of \(O\), and \eqref{eq:count} gives \(\chi(s_i,u)\ge2(2j+2)+f(\kappa-4)=c+4\).
\end{proof}

\begin{lemma}\label{le:bad}
Almost surely on \(\{N_k=j\}\),
\begin{enumerate}[label=(\roman*)]
\item \(\Prob(R_i\cap T_{k,i+1}\mid\cF_k)\le C2^{-(i-k)\mu^+}\) and \(\Prob(R'_i\cap T_{l,i+1}\mid\cF_k)\le C2^{-(i-l)\mu^+}\), where \(C\) does not depend on \(k\), \(i\), \(r\), \(r'\) and \(d\),
\item \(\Prob(B,\,N_{l'}=j\mid\cF_k)\le\varpi(d)\), where \(\varpi(d)\) depends only on \(q\), \(r\), \(r'\) and \(d\), and \(\varpi(d)\to0\) as \(d\to0\).
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The strands from the marks of \(W_l\) are parts of those from the marks of \(W_k\). So we can apply Lemma~\ref{le:return} with \(p=k\) and \(u=s_{k+2}\) to \(R_i\), and with \(p=l\) and \(u=s_l\) to \(R'_i\). It gives \(\chi(s_i,s_{k+2})\ge c+4\) and \(\chi(s_i,s_l)\ge c+4\). As \(c+4\in\mathcal C\), we have \(c+4\ge c^+\). Now use Lemma~\ref{le:given}(ii).

(ii) Let \(B\) occur, with \(J\) and the strands \(h\ne h'\). Then \(c_J\) has diameter at most \(\varepsilon_ds_k\). Let \(p\) be an end point of \(c_J\). It is on \(\partial W_l\), so it is outside \(Q_{s_l}\), and it is within \(\varepsilon_ds_k\) of \(\cl{Q_{s_{k+2}}}\). Let \(0<\delta_0<\frac1{100}\), and let \(d\) be so small that \(\varepsilon_ds_k\le\delta_0s_l/100\). Distances are now measured in the maximum norm.

\emph{Case 1: \(p\) has distance less than \(\delta_0s_l\) from \(Q_{s_l}\).} There is a point \(z\in\partial Q_{s_l}\) in a fixed set of at most \(10/\delta_0\) points with \(\cl{c_J}\subset Q_{3\delta_0s_l}(z)\). Each of the two \((s_{l'},\vartheta)\)-strands which contain \(h\) and \(h'\) goes from \(\partial Q_\vartheta\) to a point of \(\cl{c_J}\) and then to \(\partial Q_{s_{l'}}\). The sets \(\partial Q_\vartheta\) and \(\partial Q_{s_{l'}}\) are outside \(Q_{s_l/4}(z)\). So \(X_z(3\delta_0s_l,s_l/4)\ge4\). By Lemma~\ref{le:given}(i) this has conditional probability at most \(C\delta_0^{-1}(12\delta_0)^{A_4}\).

\emph{Case 2: \(p\) has distance at least \(\delta_0s_l\) from \(Q_{s_l}\).} There is a point \(z\) in a fixed set of at most \(C\varepsilon_d^{-2}\) points of \(Q_{s_k/3}\) with \(\nn{z-p}\le\varepsilon_ds_k\), so \(\cl{c_J}\subset\cl{Q_{2\varepsilon_ds_k}(z)}\). The point \(p\) is on an arc \(e\) in \(\Gamma_{\mathrm{out}}^{(l)}\), and it is not an end point of \(e\). From \(p\) the arc \(e\) goes in both directions to points on \(\partial Q_\vartheta\) or on \(\partial Q_{s_l}\), since it meets the complement of \(Q_\vartheta\) and can only end on \(\partial Q_{s_l}\). This gives two crossings of \(Q_{\delta_0s_l/2}(z)\setminus\cl{Q_{2\varepsilon_ds_k}(z)}\). The strand \(h\) starts on \(\partial Q_{s_l}\), meets \(\cl{c_J}\), and then hits \(\partial Q_{s_{l'}}\). This gives two more crossings, and \(h'\) gives another two. The arc \(e\) and the strands \(h\) and \(h'\) have disjoint parameter intervals. So \(X_z(2\varepsilon_ds_k,\delta_0s_l/2)\ge6\). By Lemma~\ref{le:given}(i) this has conditional probability at most \(C\varepsilon_d^{-2}(4\cdot2^r\varepsilon_d/\delta_0)^{A_6}\).

Since \(A_4>1\), the first bound is small if \(\delta_0\) is small. Since \(A_6>2\), for fixed \(\delta_0\) the second one tends to zero as \(d\to0\).
\end{proof}

\begin{lemma}\label{le:net}
Suppose that \(T_{k,m}\) occurs, but not \(B\) and none of the events \(R_i\) \((l\le i<m)\) and \(R'_i\) \((l'\le i<m)\). Then almost surely at least \(f\) gaps of \(W_l\) contain a point of the net which survives until \(m\).
\end{lemma}

\begin{proof}
By \ref{f:mono} at least \(f\) gaps of \(W_l\) contain a point which survives until \(m\). Let \(y\) be such a point in one of these gaps, and suppose that no point of the net in this gap survives until \(m\). Let \(J\) be the piece with \(y\in J\), and \(u\), \(u'\) its ends, in the order \(u,y,u'\) on the circle. Then \(u\ne y\ne u'\).

\emph{A strand meets \([u,y)\), and a strand meets \((y,u']\).} If \(u\) is a mark, this is clear, since a strand starts there. Let \(u\) be a point of the net. If no strand meets \([u,y)\), then no strand meets \([u,y]\), and this arc has a neighbourhood in \(\cl\D\) which no strand meets. So \(u\) survives together with \(y\), a contradiction. The same holds for \(u'\).

\emph{They are different strands.} Suppose that the strand \(h\) meets \([u,y)\) in \(b\) and \((y,u']\) in \(b'\). Let \(\Omega\) be the component of \(\D\setminus\hat h\) that contains \(0\). As \(y\) survives, \(\Omega\) contains the points of \(\D\) near \(\hat y\). Let \(v\) be a point of the circle which is not on \(\hat h\) and not on the arc \([b,b']\) through \(y\). If the points of \(\D\) near \(v\) belonged to \(\Omega\), there would be a path in \(\Omega\) from \(y\) to \(v\), and it would separate \(b\) from \(b'\) in \(\cl\D\). This is impossible, because \(\hat h\) is connected. As \(2j\ge2\) there is another strand \(i\ne h\). If its mark \(x_i\) is in \([b,b']\subset J\), then it is an end of \(J\), since there are no marks in the interior of \(J\), and so \(x_i=b\) or \(x_i=b'\) is on the strand \(h\). Almost surely this does not happen: \(h\) does not hit marks other than the end of its curve, and it stops on \(\cl{Q_{s_m}}\) before the curve ends. So \(x_i\) is outside \([b,b']\) and not on \(\hat h\), and it is not on the boundary of \(\Omega\). If the strand \(h\) is explored first, the mark \(x_i\) is lost. As in the proof of \cite[Lemma~9]{PeiA}, the strand \(i\) can then hit \(\cl{Q_{s_m}}\) only in the tip of \(h\). But almost surely two different \((s_m,\vartheta)\)-strands have different tips, by Lemma~\ref{le:given}(iii) with \(m-1\) in place of \(k\) and \(\nu\to0\). This contradicts \(N_m=j\).

\emph{Conclusion.} So there are strands \(h\ne h'\) and points \(b\in J\cap\hat h\) and \(b'\in J\cap\hat h'\). As no \(R_i\) occurs, no strand hits \(\partial Q_{s_{k+2}}\): at such a time it would have hit \(\cl{Q_{s_i}}\) and not yet \(\cl{Q_{s_{i+1}}}\) for some \(l\le i<m\). The strands start on \(\partial Q_{s_l}\), so they stay in \(Q_{s_{k+2}}\). As no \(R'_i\) occurs, no strand hits \(\partial Q_{s_l}\) after it has hit \(\cl{Q_{s_{l'}}}\). Since \(Q_{s_l}\subset W_l\), the strands visit \(\partial W_l\) only before they hit \(\cl{Q_{s_{l'}}}\). So \(h\) is at \(b\) before it hits \(\cl{Q_{s_{l'}}}\). Between these two times it meets \(\cl{c_J}\), because the closure of \(\varphi_l(c_J)\) separates \(J\) from the image of \(\cl{Q_{s_{l'}}}\) in \(\cl\D\). The same holds for \(h'\). So \(B\) occurs, a contradiction.
\end{proof}

\subsection{The recursion}\label{sec:recursion}

\begin{proof}[Proof of Proposition~\ref{pr:K}]
Let \(\Delta=\mu^+-\mu>0\), \(\widehat K_n=2^{n\mu}K_n\) and \(\widehat K_{<n}=\max_{n'<n}\widehat K_{n'}\). Let \(n>r'\), \(k\ge1\), \(m=k+n\), and let \(N_k=j\). Let \(0<\nu<\frac12\). By Lemma~\ref{le:net} the event \(T_{k,m}\) is almost surely contained in the union of the following events. We bound their conditional probabilities given \(\cF_k\).
\begin{enumerate}[label=(\arabic*)]
\item \(R_i\cap T_{k,m}\) with \(l\le i<m\). By \ref{f:mono} \(T_{k,m}\subset T_{k,i+1}\cap T_{i+1,m}\), and \(R_i\cap T_{k,i+1}\) is in \(\cF_{i+1}\). So by \eqref{eq:K} and Lemma~\ref{le:bad}(i) the sum over \(i\) is at most
\[
\sum_{i\ge k+r}C2^{-(i-k)\mu^+}K_{m-i-1}\le C2^{-n\mu}\sum_{i\ge k+r}2^{\mu-(i-k)\Delta}\,\widehat K_{<n}\le C_12^{-r\Delta}\cdot2^{-n\mu}\widehat K_{<n}.
\]
\item \(R'_i\cap T_{k,m}\) with \(l'\le i<m\). In the same way, with \(T_{k,m}\subset T_{l,i+1}\cap T_{i+1,m}\), the sum is at most
\[
\sum_{i\ge k+r'}C2^{-(i-l)\mu^+}K_{m-i-1}\le C_12^{r\mu-(r'-r)\Delta}\cdot2^{-n\mu}\widehat K_{<n}.
\]
\item \(B\cap T_{k,m}\). As \(T_{k,m}\subset T_{l',m}\), the probability is at most \(\varpi(d)K_{n-r'}\le\varpi(d)2^{r'\mu}\cdot2^{-n\mu}\widehat K_{<n}\).
\item \(T_{k,m-1}\cap\mathcal N_m(\nu)\). By \eqref{eq:K} and Lemma~\ref{le:given}(iii) with \(m-1\) in place of \(k\), the probability is at most \(\varepsilon(2\nu)K_{n-1}\le\varepsilon(2\nu)2^\mu\cdot2^{-n\mu}\widehat K_{<n}\).
\item \(N_m=j\), \(\mathcal N_m(\nu)\) does not occur, and there are points \(y_g\) of the net in \(f\) different gaps of \(W_l\) which all survive until \(m\). Given \(\cF_l\) and \(N_l=j\), the strands from the marks of \(W_l\) have the law \(\sum_\alpha p_\alpha P_\alpha\). For each choice of \(\mathbf y=(y_g)\) the event is contained in \(\mathcal S_{\nu,\mathbf y}\) for \(W=W_l\) and \(s=s_m\). As \(Q_{2s_m}\subset Q_{s_l}\subset W_l\) and \(\CR(W_l)\ge s_l\), Proposition~\ref{pr:sle}(i) bounds its probability given \(\cF_l\) by \(C(\nu)2^{-(m-l)\beta(c)}\le C(\nu)2^{r\mu}2^{-n\mu}\). There are at most \((1/d+4j)^f\) choices of \(\mathbf y\).
\end{enumerate}
Here \(C_1\) does not depend on \(r\), \(r'\), \(d\) and \(\nu\). Choose first \(r\) with \(C_12^{-r\Delta}\le\frac18\), then \(r'\) with \(C_12^{r\mu-(r'-r)\Delta}\le\frac18\), then \(d\) so small that Section~\ref{sec:net} and the proof of Lemma~\ref{le:bad} apply and \(\varpi(d)2^{r'\mu}\le\frac18\), and \(\nu\) with \(\varepsilon(2\nu)2^\mu\le\frac18\). This gives
\[
\widehat K_n\le\tfrac12\widehat K_{<n}+C_2\quad(n>r'),\qquad C_2=(1/d+4j)^f\,C(\nu)\,2^{r\mu},
\]
and \(\widehat K_n\le2^{r'\mu}\) for \(n\le r'\). By induction \(\widehat K_n\le2^{r'\mu}+2C_2\) for all \(n\). This completes the proof of Proposition~\ref{pr:K}, of \eqref{eq:mu} and of Proposition~\ref{pr:charge}.
\end{proof}

\section{The lower bound for the loops}

\begin{proposition}\label{pr:lower}
Let \(4<\kappa\le6\), and let \(w\) be a word with \(2j\) changes of colour and \(f\) pairs of equal neighbours as in Section~1. There is \(c>0\) with \(\Prob(\mathcal V_w(s,1))\ge c\,s^{\beta_w}\) for \(0<s<1\).
\end{proposition}

By Lemma~\ref{le:charge}(ii) this implies the lower bound in Theorem~\ref{th:cle}, because for all \(j\ge1\) and \(0\le f\le2j\) there is such a word.

\begin{proof}
We follow \cite[Section~6]{PeiA}. It is shown there that there are a point \(z\in Q_\vartheta\), a number \(l\), a pattern \(\alpha'\in\LP_j\) and an event \(E\) with positive probability, on which there is a random domain \(W'\subset Q_\vartheta\) with \(2j\) marks, whose boundary consists of arcs of loops, such that \(\cl{Q_{2^{-l}}(z)}\subset W'\), and given \(E\) and the arcs outside of \(W'\), the \(j\) curves in \(W'\) which join the marks have the law \(P_{\alpha'}\). Moreover, if all \(2j\) strands from the marks hit \(\cl{Q_s(z)}\), where \(s<2^{-l}\), then each of them is the end of an arc of a loop which joins \(\partial Q_\vartheta\) with \(\cl{Q_s(z)}\). We call these arcs \(H_1,\dots,H_{2j}\), in cyclic order. A loop which meets \(W'\) and does not contain one of the \(j\) curves is contained in \(\cl{W'}\). So \(H_1,\dots,H_{2j}\) are all arcs of loops which start on \(\partial Q_\vartheta\), do not return there, and end at their first point on \(\cl{Q_s(z)}\).

For \(i\in I_w\) let \(y_i\) be the prime end of \(W'\) between the \(i\)-th and the next mark which divides the boundary arc between them into two arcs of the same harmonic measure from \(z\). By Proposition~\ref{pr:sle}(ii), with \(z\) in place of \(0\), the event \(\mathcal S_{\mathbf y}\) has conditional probability at least \(Ys^{\beta_w}\), given \(E\) and the arcs outside of \(W'\), where \(Y>0\) is random and does not depend on \(s\). So it has probability at least \(cs^{\beta_w}\).

Suppose that \(\mathcal S_{\mathbf y}\) occurs. We show that \(\mathcal V_w(s,2^{-l})\) occurs around \(z\). Every \(H_i\) contains exactly one crossing \(\ell_i\) of \(Q_{2^{-l}}(z)\setminus\cl{Q_s(z)}\), because it ends when it hits \(\cl{Q_s(z)}\). Let \(e\) be another crossing. Follow the loop of \(e\) from the inner end of \(e\) along \(e\) until it returns to \(\cl{Q_s(z)}\). It does so before it hits \(\partial Q_\vartheta\), since otherwise \(e\) would be contained in one of the \(H_i\). This part of the loop starts and ends on \(\partial Q_s(z)\), and it contains exactly two crossings, one at its beginning and one at its end. It does not cross the \(H_i\), so both are in the same sector between two consecutive ones of the \(\ell_i\). Hence there is an even number of other crossings between \(\ell_i\) and \(\ell_{i+1}\). For \(i\in I_w\) the point \(y_i\) is not lost. So there is a path from \(z\) to \(y_i\) in the component containing \(z\) of the complement of the strands in \(W'\). After its last visit to \(\cl{Q_s(z)}\) it stays between \(H_i\) and \(H_{i+1}\), and it leaves \(Q_{2^{-l}}(z)\). So a part of it is a path as in the definition of \(\mathcal V_w\).

By translation and scale invariance \(\Prob(\mathcal V_w(2^ls,1))\ge cs^{\beta_w}\) for \(s<2^{-l}\). This is the claim, with \(2^ls\) in place of \(s\).
\end{proof}

\section{Isoradial graphs}\label{sec:isoproof}

\begin{proof}[Proof of Theorem~\ref{th:iso}]
By \cite[Theorem~1.4]{DLM}, for \(i=1\) and every even \(i\) there is \(c>0\) such that for all \(R>r\) with \(r\) large enough
\[
c\,\phi(\mathcal A_i(r,R))\le\phi_G(\mathcal A_i(r,R))\le c^{-1}\phi(\mathcal A_i(r,R)),
\]
where \(c\) does not depend on \(r\) and \(R\). The theorem is stated there for the measure with free boundary conditions, which is the only one by \cite[Theorem~1.1]{DLM}. There the origin is a vertex of \(G\). A bounded translation achieves this, and it changes the radii by a bounded amount. In \cite{DLM} the square lattice has faces with sides \(\sqrt2\) and may be turned by \(45\) degrees. When the annulus is replaced by a smaller one inside it, \(\mathcal A_i\) can only become more likely. So the event for one shape of the boxes lies between two events for the other shape, with radii changed by a factor of at most \(2\), and this does not affect the exponents. The values on \(\Z^2\) are given by \cite[Theorem~1.4]{PeiN} for \(i=1\) and by \cite[Theorem~1]{PeiA} for \(i=2j\). Both are uniform in the inner radius.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{co:lattices}]
The function \(y(\theta)=\sqrt q\sin(\varrho(\pi-\theta))/\sin(\varrho\theta)\) decreases from \(\infty\) to \(0\) on \((0,\pi)\), and \(y(\theta)y(\pi-\theta)=q\). On the square lattice let \(y_1=y(\theta)\). Then \(y_2=q/y_1=y(\pi-\theta)\), and the faces are the rectangles inscribed in the unit circle with these central angles.

If three angles in \((0,\pi)\) have sum \(2\pi\), then \(y(\theta_1),y(\theta_2),y(\theta_3)\) satisfy the equation in (ii) \cite[Section~2]{DLM}. Conversely let \(y_1,y_2,y_3>0\) satisfy it, with \(y_i=y(\theta_i)\). The equation reads \(y_3(y_1y_2+y_1+y_2)=q-y_1y_2\). So \(y_1y_2<q\), that is, \(\theta_1+\theta_2>\pi\), and \(\theta'=2\pi-\theta_1-\theta_2\in(0,\pi)\). The number \(y(\theta')\) satisfies the same linear equation as \(y_3\). So \(\theta_3=\theta'\), and the three angles have sum \(2\pi\). Three points on the unit circle with these central angles are the corners of a triangle whose interior contains the centre. Its translates and their images under a half-turn tile the plane. This is the triangular lattice with the weights \(y_1,y_2,y_3\).

The hexagonal lattice is dual to the triangular lattice, with \(q/y_i\) in place of \(y_i\), and the dual of an isoradial graph is isoradial. A linear image changes the boxes into parallelograms. They are compared with boxes whose radii are changed by a constant factor, as in the proof of Theorem~\ref{th:iso}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{co:two}]
For a vertex \(x\) the graph \(G-x\) is again a doubly periodic isoradial graph, and only finitely many of these graphs are different. So the constants in Theorem~\ref{th:iso} can be chosen for all of them at once. Let \(\pi_x(R)\) be the probability that \(x\) is joined to the boundary of the box of radius \(R\) around \(x\). It is at most the probability of \(\mathcal A_1(r_0,R)\) for \(G-x\). Conversely, opening all edges in and near the box of radius \(r_0\) costs a constant factor, by finite energy and positive association. So \(\pi_x(R)=R^{-\xi_1+o(1)}\), uniformly in \(x\).

Let \(R=|x-y|/4\). The boxes of radius \(R\) around \(x\) and \(y\) are disjoint. If \(x\leftrightarrow y\), then \(x\) and \(y\) are joined to the boundaries of their boxes. So \(\phi_G(x\leftrightarrow y)\) is at most the product of the probabilities of these two events in the two boxes with wired boundary conditions. By the crossing bounds for all boundary conditions \cite[(1.3)]{DLM}, whatever happens in the box of radius \(R/2\), with probability at least \(c>0\) there is a dual-open circuit around it in the box of radius \(R\). Inside the outermost such circuit the boundary condition is free. So the two factors are at most \(c^{-1}\pi_x(R/2)\) and \(c^{-1}\pi_y(R/2)\).

For the lower bound suppose that there is an open circuit around \(x\) between the distances \(8R\) and \(16R\), that \(x\) is joined to distance \(16R\) from \(x\), and that \(y\) is joined to distance \(20R\) from \(y\). Then both paths meet the circuit, so \(x\leftrightarrow y\). By positive association the probability is at least \(c\,\pi_x(16R)\,\pi_y(20R)\).

For the Potts model with \(q\in\{2,3\}\) states let the spins take values in \(q\) unit vectors of \(\R^{q-1}\) with pairwise inner product \(-1/(q-1)\), and give each cluster of \(\phi_G\) an independent uniform spin. This is the Potts model in which an edge \(e\) has the weight \(1+y_e\) if its two spins agree and \(1\) if not. Spins in different clusters are independent with mean zero. So the correlation \(\E[\sigma_x\cdot\sigma_y]\) is \(\phi_G(x\leftrightarrow y)\), and \(2\xi_1\) is \(\frac14\) for \(q=2\) and \(\frac4{15}\) for \(q=3\).
\end{proof}

\paragraph{Why words with equal neighbours are not covered.} The comparison in \cite{DLM} changes the graph step by step by star-triangle transformations. These keep the connections between the vertices of a fixed row, but not the paths. So the arm event is first replaced by an event that is stated only through such connections: for \(2j\ge4\) alternating arms, \(j\) vertices near the origin are connected to far vertices in \(j\) different clusters, and for two arms there are one open and one dual-open connection. Two disjoint open arms in the same cluster cannot be described in this way, and the number of disjoint paths can change. For example, let all three edges of a star with ends \(A,B,C\) and centre \(O\) be open. A path can use \(A,O,C\) while a disjoint path passes through \(B\). The star may be replaced by a triangle in which only \(AB\) and \(BC\) are open. Then every open path from \(A\) to \(C\) through the triangle uses \(B\). We do not know whether Theorem~\ref{th:main} holds for words with equal neighbours on isoradial graphs other than \(\Z^2\).

\section{Open questions}

We leave open words with three or more equal neighbours. Then two free paths in the same gap have to be disjoint, and the charge does not contain this condition. For words with only one colour a condition of this kind defines the backbone. We also leave open the case \(q=4\) and arms in a half-plane.

\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, check the identities of Section~\ref{sec:sle} numerically, carry out separate informal checks of the argument and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}